%% file: Paper/main.tex
\documentclass[11pt,letterpaper]{article}
\input{preamble}

\input{algorithms/layout}
\title{Factoring Bivariate Polynomials\\over Finite Fields}
\author[1]{Xuda Ye}
\author[2]{Zhihan Zhang}
\affil[1]{Department of Mathematics, Purdue University}
\affil[2]{Department of Computer Science and Operations Research, Université de Montréal}
\hypersetup{pdfauthor={Xuda Ye, Zhihan Zhang}}
\date{}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\input{sections/01-introduction}
\Needspace{12\baselineskip}
\input{sections/02-local}
\Needspace{12\baselineskip}
\input{sections/03-projection}
\Needspace{12\baselineskip}
\input{sections/04-recombination}
\FloatBarrier
\Needspace{12\baselineskip}
\input{sections/05-shear}
\Needspace{12\baselineskip}
\input{sections/06-cycles}
\Needspace{12\baselineskip}
\input{sections/07-small}
\FloatBarrier
\Needspace{12\baselineskip}
\input{sections/08-factorization}
\FloatBarrier
\input{sections/ai-use}

\clearpage
\appendix
\input{appendices/a-planes}
\Needspace{12\baselineskip}
\input{appendices/b-absolute}
\input{appendices/c-precision}
\clearpage
\input{appendices/c-experiments}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}

%% file: Paper/preamble.tex
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage[ruled,vlined,linesnumbered,nokwfunc]{algorithm2e}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{finite fields, polynomial factorization, random projections, bit complexity}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Factoring Bivariate Polynomials over Finite Fields},
  pdfsubject={Bit complexity of dense bivariate factorization over finite fields},
  pdfkeywords={\PaperKeywords}}
\usepackage[figure,table]{hypcap}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theorembodyfont{\normalfont}

\newcommand{\ProofEndMark}{\unskip\nobreak\hfill\enskip\mbox{$\square$}}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\ProofEndMark\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\input{layout}

%% file: Paper/algorithms/layout.tex
\IfSocketExistsTF{hyp/raisedlink}{%
  \NewSocketPlug{hyp/raisedlink}{algorithm}{%
    \vbox to 0pt{\kern-22pt\hbox{#1}\vss}\nointerlineskip}
  \newcommand{\RaiseAlgorithmTarget}{%
    \AddToHookNext{makelinktarget}{%
      \advance\normalbaselineskip by 22pt
      \AssignSocketPlug{hyp/raisedlink}{algorithm}}}
  \AddToHook{cmd/algocf@caption@algo/before}{\RaiseAlgorithmTarget}
  \AddToHook{cmd/algocf@caption@proc/before}{\RaiseAlgorithmTarget}
}{}
\DontPrintSemicolon
\SetAlgoCaptionSeparator{.}
\SetAlCapFnt{\small\color{Ink}}
\SetAlCapNameFnt{\small\color{Ink}}
\SetAlCapNameSty{textbf}
\SetAlFnt{\small}
\SetNlSty{textnormal}{\color{Accent}}{}
\SetArgSty{textnormal}
\SetFuncSty{textsc}
\SetFuncArgSty{textnormal}
\SetProcNameSty{textsc}
\SetProcArgSty{textnormal}
\SetProcFnt{\small\color{Ink}}
\SetProcNameFnt{\small\color{Ink}}
\SetProcArgFnt{\small\color{Ink}}
\newcommand{\CallProc}[1]{\hyperref[proc:#1]{\textsc{#1}}}
\SetKwProg{Fn}{function}{}{}
\SetKw{KwBreak}{break}
\SetKw{KwContinue}{continue}
\SetKw{KwTrue}{true}
\SetKwFunction{FRecombine}{Recombine}
\SetKwFunction{FSquarefree}{Squarefree}
\SetKwFunction{FFactor}{Factor}

%% file: Paper/sections/01-introduction.tex
\section{Factoring over a finite field}\label{sec:introduction}
We factor a nonzero polynomial $F\in K[X,Y]$ over a finite field $K$.
The input gives the characteristic $p$ in binary and, for a proper
extension of $\mathbb F_p$, one monic irreducible polynomial defining
$K$ over $\mathbb F_p$. We measure the degree and coefficient length by
\begin{equation*}
  d=\deg F,\qquad M=\lceil\log |K|\rceil,
\end{equation*}
where the degree is total and logarithms are binary, except for $\ln$.
The input lists all $\binom{d+2}{2}$ coefficients in the given power
basis. Each prime field coordinate is an integer in
$[0,p)$ and occupies $\lceil\log p\rceil$ bits,
including leading zeros. The table has no index of nonzero entries.
We use lexicographic order with $X$ before $Y$ and normalize
each factor to have leading coefficient one in the original coordinates.

We count bit operations, including memory access, independent fair
random bits, failed trials and output. We allow random access with
the bit cost of the address and the data accessed. A Las Vegas
algorithm terminates almost surely and is correct whenever it returns.
The expectation is over its random choices for each fixed input.
We write $\widetilde O$ to suppress fixed powers of $\log(d+M+2)$.
A nonzero constant is returned as a scalar in $\widetilde O(M)$ bit
operations.

\begin{maintheorem}\label{thm:factor}
For $d\Ge1$ a uniform Las Vegas algorithm computes the leading
coefficient of $F$, its distinct normalized irreducible factors over
$K$ and their multiplicities in expected bit time
\begin{equation}\label{eq:main}
  \widetilde O\bigl(dM\max\{d,M\}\bigr).
\end{equation}
\end{maintheorem}

There is no restriction on the relative sizes of $d$ and $M$.
For $K=\mathbb F_p$ we have $M=\lceil\log p\rceil$.
For $K=\mathbb F_{p^k}$ the length $M=\lceil k\log p\rceil$ can
grow even in fixed characteristic.

\subsection{The dense input length}
\begin{maincorollary}\label{cor:tight}
For $M\Le d$ the bound in Theorem~\ref{thm:factor} is optimal up to
logarithmic factors. Over every fixed finite field the expected bit
cost is $\widetilde O(d^2)$ and the degree exponent two is optimal.
\end{maincorollary}

\begin{proof}
Fix the coefficient of $X^d$ to be one. The other
$\binom{d+2}{2}-1$ coefficients are arbitrary. Multiplication recovers
the input from every complete answer. Counting distinct binary strings
therefore gives a worst-case output length of $\Omega(d^2M)$ bits.
The same lower bound holds for expected time, since even the shortest
correct answers distinguish the inputs. For $M\Le d$, \eqref{eq:main}
gives $\widetilde O(d^2M)$.
\end{proof}

The ratio of \eqref{eq:main} to the table length is bounded, up to
logarithmic factors, by $\max\{1,M/d\}$. The same optimality statement
thus holds whenever $M/d$ is at most a fixed power of $\log(d+M+2)$.
For example, when $M$ has order $d$, the table itself has order $d^3$
bits. For $d\Ge3$ even deciding irreducibility requires reading a
constant fraction of the table in the worst case.

\begin{proposition}\label{prop:reading}
Let $d\Ge3$. On some fixed squarefree input of degree $d$, every
Las Vegas algorithm deciding irreducibility over $K$ reads at least
$Md(d+1)/2$ coefficient bits almost surely. If the algorithm terminates
almost surely and has error probability at most $\delta<1/2$ on each
input, the same lower bound multiplied by $1-2\delta$ holds in
expectation.
\end{proposition}

\begin{proof}
Take a monic irreducible $g\in K[X]$ of degree $d-1$ and set
$F=(X-1)g$. It is squarefree and reducible.
For every $c\in K^\times$ and $i,j\Ge0$ with $j>0$ and $i+j\Le d$,
consider the perturbation
\begin{equation*}
  (X-1)g(X)+cX^iY^j.
\end{equation*}
It is absolutely irreducible. Indeed $g(0)g(1)\ne0$, so it
is primitive in $Y$ over $\overline K[X]$ and satisfies Eisenstein's
criterion at $X-1$.

There are $d(d+1)/2$ entries involving $Y$. Every bit of each such
entry of $F$ can be changed from zero to one to give a valid nonzero
coefficient, since $2^a<p$ for $0\Le a<\lceil\log p\rceil$.
There are at least $M$ bits in each entry. Run the algorithm on $F$
and on one changed input with the same random bits. Until the changed
bit is read the runs agree. If neither run reads it, one answer must
be wrong, apart from a null event. Thus each indicated bit is read on
$F$ with probability at least $1-2\delta$. Sum these probabilities.
For zero error all the indicated bits are read almost surely.
\end{proof}

\subsection{Earlier bounds}
Over a fixed finite field, \citet{KaltofenShoup} gave a randomized
algorithm for univariate factorization using an expected
$O(d^{1.815})$ field operations. Fast modular composition led to the classical
$d^{3/2+o(1)}$ expected bit bound of
\citet[Theorem~8.6]{KedlayaUmans}. Thus factoring a single
degree $d$ line restriction costs less than reading the dense
bivariate table. For varying fields we use the more precise
dependence on the characteristic and extension degree in
\citet[Corollary~5.1]{HLFactor}.

For bivariate polynomials \citet[Theorems~4.2 and~6.3]{GaoLauder}
analyzed Hensel lifting on uniformly distributed inputs.
For example, when $|K|>4d^2$ their second estimate averages over
polynomials of total degree $d$ that are monic of degree $d$ in
the first variable. With fast arithmetic one run of their
Algorithm~6.2 uses, on average, nearly linear time in the number
of coefficients, measured in field operations apart from univariate
factorization. In Theorem~\ref{thm:factor}
the input is fixed throughout the expectation.

For each fixed input of positive partial degrees $d_X,d_Y$ with
$|K|\Ge10d_Xd_Y$, \citet[Theorem~2]{Lecerf} gives a randomized
reduction to univariate factorizations of degree sum at most
$d_X+d_Y$. Apart from sampling, a trial uses
$\widetilde O([K:\mathbb F_p](d_Xd_Y)^{3/2})$ prime field operations.
It detects failure and succeeds with probability at least one half.
For a fixed field one can use an extension of degree
$O(\log(d+2))$ and descend by products of conjugates. Sampling
and arithmetic then cost only logarithmic factors per element.
The resulting expected bit bound is $\widetilde O(d^3)$.
Theorem~\ref{thm:factor} reduces this to $\widetilde O(d^2)$.

\subsection{Local factors and recombination}
After passing to a sufficiently large finite extension and choosing
affine coordinates, a squarefree bivariate polynomial has a squarefree
line specialization of the same degree. Each irreducible factor over
the working field then gives a block of local factors on the fiber.
We seek these blocks.

Let $r$ be the number of local factors. In the logarithmic derivative
method of \citet{BHKS}, each local factor gives a column and the
indicators of the desired blocks satisfy linear equations.
A separate expansion of each column to precision proportional to $d$
can involve order $rd^2$ coefficients. In the integer case,
\citet[Lemma~3.3]{YZ} apply a common random functional to all
the columns by descending a product tree. We use the same operation
over a polynomial residue ring. One pairing per column gives a
sequence of coefficients at infinity. For a fixed vector, if the
first $r$ coefficients are dependent as linear forms in the random
weights, its logarithmic derivative sum agrees modulo the lifting
power, after clearing a denominator of degree less than $r$, with
a polynomial of bounded degree. In large characteristic a
derivative separates the blocks. In small characteristic we use the
prime field equation on additional fibers.

Even after this projection, solving a system of order $r$ can cost
more than reading the input. We change the coordinates by a cubic
polynomial and remove all factors of small total degree before
solving the system. A bound for short Frobenius cycles controls the
number of remaining local factors. The geometric conditions used in
this count need no algorithmic test. We check the degrees and products
of the proposed factors directly.

Section~\ref{sec:local} gives the local arithmetic and certification.
Sections~\ref{sec:projection} and~\ref{sec:recombination} derive the
projection tests. The change of coordinates in Section~\ref{sec:shear}
and the cycle count in Section~\ref{sec:cycles} give the squarefree
algorithm of Section~\ref{sec:small}. Section~\ref{sec:factorization}
restores multiplicities, descends to $K$ and separates the cost of
univariate factorization. Appendices~\ref{sec:planes}
and~\ref{sec:absolute} treat ordinary and absolute factorization
by plane sections in three or more variables.

On a regular line one can sometimes identify the blocks well before
one can reconstruct the factors. Appendix~\ref{sec:early} fixes the
fiber and samples the remaining coefficients of a bounded number of
blocks. Over a fixed field we obtain a recovery probability at the
critical precision and show why $O(\sqrt r)$ orders usually suffice
for grouping under the stated degree conditions. Theorem~\ref{thm:factor}
makes no distributional assumption on the input.

%% file: Paper/sections/02-local.tex
\section{Local factors and exact certification}\label{sec:local}
We work over $L=\mathbb F_q$ in a power basis over $\mathbb F_p$.
The polynomial to be recombined will be monic in $Y$. Its coefficients
are polynomials in $T$. This makes reduction modulo a power of an
irreducible polynomial in $L[T]$ play the role of reduction modulo
a prime power in \citet[Section~2]{YZ}.

\subsection{Arithmetic and field representations}
In the bivariate algorithm all table lengths and extension degrees
are polynomially bounded in $d+M$. Their logarithms are therefore
covered by the convention in Section~\ref{sec:introduction}.
Over $L$, polynomial multiplication, monic division, extended gcd,
multipoint evaluation and interpolation at distinct points take
$\widetilde O(v\log q)$ bit operations for total length $v$.
The same bound applies to a rectangle of $v$ coefficients for bivariate
multiplication. A power basis of degree $e$ over $L$ introduces a
factor $e$. These bounds allow a fixed number of field extensions,
with $e$ the product of their degrees.

Indeed, pack the polynomial axes and the field basis axes in mixed
radices exceeding the sums of the corresponding degrees. For products
of arrays fitting the same rectangle the padded size increases by a
constant factor. Each integer digit needs
$O(\log p+\log(ev[L:\mathbb F_p]+2))$ bits to hold the sum of the
products contributing to it. Fast integer multiplication
\citep{HarveyHoeven}, followed by reduction of the digits and then
of the field axes, gives the claim. Reduce lower coefficients before
performing any higher monic division, and keep them reduced during
each operation of that division.
For these reductions, reverse the monic divisor and double the
precision of the reciprocal by $u\mapsto u(2-au)$ for a series $a$.
Induction on the number of axes extends the division bound
to monic quotient rings.

Use fast integer division and extended gcd over the prime field
\citep[Chapters~1 and~2]{BrentZimmermann}, and the fast polynomial
Euclidean algorithm over fields \citep[Chapter~11]{MCA}.
Balanced product and remainder trees have logarithmic depth and
linear total degree on each level. These give the evaluation bound,
and interpolation follows by combining residues with the Chinese
remainder theorem. A uniform element of a field in a power basis is
sampled one prime field coordinate at a time by binary rejection,
with fewer than two trials in expectation per coordinate.

We use a fixed rational exponent
\begin{equation}\label{eq:omega}
  \frac94<\omega<\frac73.
\end{equation}
We use only the upper bound on the asymptotic rank over $\mathbb Q$.

\begin{lemma}\label{lem:kernel}
Over $\mathbb F_p$ one can multiply two $r$ by $r$ matrices, or find
a basis for the kernel of a matrix with $r$ columns and $O(r)$ rows,
in $\widetilde O(r^\omega\log p)$ bit operations, uniformly in $p$.
\end{lemma}

\begin{proof}
By \citet[Corollary~1.2]{OpenAIExact}, the $j$-th root of the
rank over $\mathbb Q$ of multiplication at side $2^j$ tends to
$2^{9/4}$. Indeed the corresponding tensor is the $j$-th tensor
power of the one at side two. Fix a side $b=2^j$ with a rational
bilinear formula using $R<b^\omega$ products. One can find such
a formula by enumerating finite descriptions and checking the
coefficients of every input pair. The search cost is independent
of $r,p$.

Lift entries to $[0,p)$ and pad with zeros to the least power
$b^k\Ge r$. Multiply each of the two input maps and the output
map of the formula by a common positive denominator $D$. One
level of block multiplication now gives $D^3$ times the product.
Recursion over the integers gives $D^{3k}$ times the product.
Divide each entry exactly before reducing modulo $p$. This works
also when $p\mid D$.

Each fixed linear map increases the maximum entry length by at
most a constant. There is only one scalar multiplication on each
path through the recursion, at a leaf. Thus all integers have
$O(\log p+k)$ bits. At depth $i$ the linear maps use
$O(R^i b^{2(k-i)})$ integer operations. Summing over the levels,
including the $R^k$ leaf products, gives the required bit bound
since $\max\{2,\log_b R\}<\omega$.

For the kernel, recursively find a nonsingular submatrix of order
equal to the rank and its inverse. A single column requires one scan.
Split the columns into halves and recurse on the first half. Move
its selected rows and columns first. Write $A$ for the selected
square matrix, $B$ for the rest of its rows in the second half,
and $C,D$ for the remaining rows in the selected columns and the
second half, respectively. The omitted first-half columns already
belong to the span of the selected ones. Recurse on $D-CA^{-1}B$.
The union of the two selections gives the required minor of the
original matrix by block elimination. The same two block triangular
operations and the two returned inverses give its inverse. Empty
selections require no inversion.

At a node with $v$ columns and $u$ rows, blocking the rows in groups
of $v$ bounds the work outside the recursion by
$\widetilde O((1+u/v)v^\omega\log p)$. At depth $j$ there are at most
$2^j$ nodes, $u=O(r)$ and $v=O(r/2^j)$. The sum fits the bound since
$\omega>2$. Finally solve for the selected variables on the selected
rows with the remaining variables free, using one matrix product.
\end{proof}

In a degree $a$ extension of a field of size $Q$, at least half the
elements have degree $a$. For $a\Ge2$ the union of proper subfields
containing the base field has size at most
$\sum_{j=1}^{\lfloor a/2\rfloor}Q^j\Le Q^a/2$.
Counting orbits, a uniform monic polynomial of degree $a$ is
irreducible with probability at least $1/(2a)$. To test it, require
that it divide $X^{Q^a}-X$ and have gcd one with $X^{Q^{a/l}}-X$
for each prime divisor $l$ of $a$. The criterion follows from the
degrees of the distinct roots of $X^{Q^a}-X$. Trial division of $a$
and at most $a$ successive $Q$-th powers in the quotient suffice.

\begin{lemma}\label{lem:field}
Given $K$ and $h\Ge1$, we can take an extension $L/K$ with
\begin{equation*}
  q=|L|>(3h+2)^{1000},\qquad \gcd([L:K],h)=1.
\end{equation*}
Use $L=K$ whenever possible. Otherwise the extension degree, the
absolute degree of $L$ and the expected bit cost of constructing
a power basis over $\mathbb F_p$ and both coordinate maps on $K$
are bounded by fixed powers of $\log(h+2)$.
\end{lemma}

\begin{proof}
The initial size comparison costs $\widetilde O(M+\log(h+2))$
bit operations. If an extension is needed, $M=O(\log(h+2))$.
Find a prime $l$ not dividing $h$ by trial division. To see that
a short search suffices, if all primes up to $2v$ divide $h$, then
\begin{equation*}
  4^v/(2v+1)\Le\binom{2v}{v}\Le h^{\log(2v)}.
\end{equation*}
Indeed, the valuation of the binomial coefficient at a prime $l$
is at most $\lfloor\log_l(2v)\rfloor$ by the factorial formula.
The inequalities fail for $v$ a sufficiently large multiple of
$\log^2(h+2)$. Take as extension degree the least power of $l$
that gives the required cardinality.

Sample a defining polynomial by the preceding test. Draw a uniform
element of the extension until its successive powers starting at one
span the field over $\mathbb F_p$. The full degree count gives at
most two trials in expectation. Express the next power in this basis.
Gaussian elimination gives the defining polynomial, both basis
changes and a left inverse for the inclusion of $K$. The dimensions
and all entry lengths are polylogarithmic in $h+2$.
\end{proof}

For a field of degree $w$ over $\mathbb F_p$ in one power basis
we use \citet[Section~4 and Corollary~5.1]{HLFactor}. With the
factor degree limit equal to the input degree $v\Ge1$, the expected
bit cost of complete univariate factorization is
\begin{equation}\label{eq:univariate}
  \bigl(v^{1/2+o(1)}+w^{o(1)}+\log p\bigr)
       \widetilde O(vw\log p).
\end{equation}
This includes multiplicities. We bound the subpolynomial factors
by constants at bounded arguments and keep them separate from
logarithmic factors.

\subsection{Coordinates and resultants}
We use the following elementary zero bound also for polynomials
over an extension of $L$. A nonzero polynomial of total degree $u$
vanishes at independent uniform elements of $L$ with probability
at most $u/q$. If its degree in the last variable is $v$, the leading
coefficient vanishes with probability at most $(u-v)/q$ by induction.
Otherwise the last variable contributes at most $v/q$.

\begin{lemma}\label{lem:resultant}
Let $A,B\in L[T,Y]$ have total degrees $u,v$, respectively.
Their resultant in $Y$ has $T$-degree at most $uv$.
If $A$ is monic in $Y$ and both polynomials have a common monic
divisor of positive $Y$-degree modulo a nonconstant $P\in L[T]$,
then $P$ divides the resultant.
\end{lemma}

\begin{proof}
Write $a,b$ for the respective $Y$-degrees. In the Sylvester
determinant every term takes $b$ coefficients of $A$ and $a$ of $B$.
Their $Y$-indices sum to $ab$, by subtracting the row shifts from
the sum of the column indices. The $T$-degree is thus at most
$bu+av-ab\Le uv$. The resultant belongs to the ideal generated by
$A,B$. Modulo $P$ it is divisible by their common monic divisor,
so it vanishes since it is constant in $Y$. Compare the
single-modulus case of \citet[Lemma~2.5]{YZ}.
\end{proof}

\begin{lemma}\label{lem:coordinates}
On inputs of total degree at most $n$, invertible affine changes of
coordinates, substitutions $X=T+G(Y)$ with $\deg G\Le3$, and
division with remainder by a monic polynomial of full $Y$-degree
cost $\widetilde O(n^2\log q)$ bits. If $q>(n+2)^6$, bivariate gcd
and exact division have the same expected bound.
\end{lemma}

\begin{proof}
Full $Y$-degree means that the $Y$-degree equals the total degree.
For the substitution split the coefficient list in $X$ at a middle
power $X^j$. Transform both halves recursively, multiplying the
upper part by $(T+G(Y))^j$. At a node of width $v$ the rectangle has
side lengths $O(v)$ and $O(n+v)$. At each depth the widths sum to
$O(n)$. Compute the powers by squaring. The same argument
applies to the inverse, and affine maps are compositions of a bounded
number of such shears, scalings, translations and swaps.
In monic division, cancelling a leading term in $Y$ does not raise
total degree. Thus reverse division over $L[T]/(T^{n+1})$ recovers
the quotient and remainder exactly.

For gcd and exact division handle zero and constant arguments
directly. Choose a uniform direction in $L^2$ for the $Y$-axis and
complete it to a basis. Require both $Y$-degrees to be full and
scale to monic polynomials. The two leading forms exclude at most
a fraction $2n/q$ of directions. This already gives exact division
after restoring scalars and coordinates.

For gcd, take $n+1$ independent uniform values of $T$. Require
distinct values and monic univariate gcds of the same degree.
Interpolate their coefficients, require full $Y$-degree and check
divisibility into both polynomials. Restart on any failure.
The true monic gcd divides each fiber gcd after specialization and
keeps its degree. The candidate thus has at least the required degree
and, on acceptance, divides the true gcd. Conversely, outside the
zeros of the nonzero resultant of the two coprime cofactors every
fiber gcd is correct. By Lemma~\ref{lem:resultant} the probability
of a collision or exceptional value is at most
$(\binom{n+1}{2}+(n+1)n^2)/q$. The expected number of trials is
bounded. Evaluation, univariate gcds, interpolation and the checks
fit the stated cost. Undo the coordinate change and normalize.
\end{proof}

We will also use that the normalized absolutely irreducible factors of
an irreducible polynomial over $L$ form one orbit under coefficient
$q$-th powers. Indeed, each orbit product is defined over $L$, so it
equals the normalized input and occurs with multiplicity one. Thus
a squarefree polynomial stays squarefree over the algebraic closure.
The argument holds in any number of variables.

\subsection{Lifting and blocks}
Let $f\in L[T,Y]$ be monic in $Y$ with $\deg_Y f=\deg f=n\Ge1$.
Every factor has full $Y$-degree by additivity, and can be made monic
by scaling. Take a monic irreducible $\pi\in L[T]$ of degree $e$ and
put $E=L[T]/(\pi)$. A fiber at $\pi$ is regular if $f\bmod\pi$ is
squarefree. For such a fiber write
\begin{equation*}
  f\bmod\pi=\prod_{i=1}^r F_i(\pi),\qquad m_i=\deg_Y F_i(\pi),
\end{equation*}
with distinct monic irreducible factors in $E[Y]$.
A block $C$ consists of the indices belonging to a single monic
irreducible factor $g$ of $f$ over $L$. Regularity implies that
$f$ is squarefree and that each index belongs to exactly one block.

Take $P=\pi^a$ for $a\Ge1$ and write $m=\deg P=ae$.
Representatives modulo a monic polynomial have degree smaller than
its degree in the division variable. As in \citet[Lemma~2.4]{YZ},
denote the monic lifts by $F_i(P)$. Thus
\begin{equation}\label{eq:lift}
  f\equiv\prod_{i=1}^r F_i(P)\pmod P,\qquad
  F_i(P)\equiv F_i(\pi)\pmod\pi,\qquad \deg_Y F_i(P)=m_i.
\end{equation}

\begin{lemma}\label{lem:lift}
The lifts in \eqref{eq:lift} are unique and compatible under reduction.
Given $f\bmod P$ and the factored fiber, all lifts and the products
in a balanced tree on them cost $\widetilde O(mn\log q)$ bits.
For the block $C$ of $g$ one has
\begin{equation}\label{eq:block}
  g\equiv\prod_{i\in C}F_i(P)\pmod P.
\end{equation}
\end{lemma}

\begin{proof}
At one node lift a factorization $A=UV\bmod\pi^j$ into two coprime
monic factors modulo $\pi$. Keep $I=V^{-1}\bmod U$ at the current
precision. At precision $\pi^{\min(2j,a)}$ set
\begin{equation*}
  R=A-UV,\qquad U_1=IR\bmod U,\qquad V_1=(R-VU_1)/U.
\end{equation*}
Since $\pi^j$ divides $R$, the available inverse suffices and the
last division is exact. Both corrections are divisible by $\pi^j$
and have degrees below their respective factors. Their product
vanishes at the new precision. Conversely the equation
$VU_1+UV_1=R$ determines the corrections uniquely by reduction
modulo $U$. After updating the factors, replace $I$ by $I(2-VI)$
modulo the new $U$. The inverse error squares.

Start the inverses by extended gcd over $E$. Descend the tree,
splitting the leaves in halves by count. The degrees at each depth
sum to at most $n$ and the precision doubles, giving the cost by monic
division over the coefficient ring. Uniqueness gives compatibility
and \eqref{eq:block} by lifting the factorization into $g$ and $f/g$.
The initial reduction of a dense $f$ costs
$\widetilde O(n(n+m)\log q)$ bits.
\end{proof}

\subsection{Exact certification}
Let $W\subseteq\mathbb F_p^r$ be the span of the block indicators,
equivalently the vectors constant on each block. Suppose we have
rows spanning $V$ with $W\subseteq V\subseteq\mathbb F_p^r$.
Group indices by equality of the corresponding columns of these rows.
For each group $C$ take the representative
\begin{equation*}
  g_C=\prod_{i\in C}F_i(P)\bmod P.
\end{equation*}
The following version of the test in \citet[Lemma~2.6]{YZ} only
requires checking degrees after the modular products.

\begin{lemma}\label{lem:certificate}
Suppose $m>n$. Accept if $\deg g_C=\deg_Y g_C$ for every group.
The test accepts precisely when $V=W$, in which case the $g_C$ are
all the monic irreducible factors of $f$. Given the lifts and a basis
of $V$, the test costs $\widetilde O(mn\log q)$ bits even on rejection.
\end{lemma}

\begin{proof}
Block indicators separate different blocks, so each group is contained
in a block. In the block of $g$ the product of its group polynomials
agrees with $g$ modulo $P$ by \eqref{eq:block}. On acceptance the
product has total degree $\deg_Y g\Le n<m$. Thus equality holds in
$L[T,Y]$. Since every group has positive degree, irreducibility of
$g$ forces a single group. All rows are then constant on the blocks.
Conversely, if $V=W$, the groups are the blocks and \eqref{eq:block}
recovers each $g$ exactly.

Sort columns of length at most $r$ and form the modular products
by balanced trees. At each depth the sum of the $Y$-degrees is at
most $n$. Since $r\Le n<m$, the stated bound includes sorting and
reading all the representatives.
\end{proof}

One can form the groups at lower precision. If all block indicators
satisfy the equations, the groups refine the irreducible blocks.
This holds over $L$ as well. A single group certifies irreducibility.
Otherwise multiply the fiber factors within each group and lift the
products together to precision $m>n$. Uniqueness gives the same
representatives as lifting the factors separately. The degree test
of Lemma~\ref{lem:certificate} then applies without change.

%% file: Paper/sections/03-projection.tex
\section{A random projection of logarithmic derivatives}\label{sec:projection}
Fix a regular fiber as in Section~\ref{sec:local}. We take
\begin{equation}\label{eq:precision}
  a=1+\lceil16n/e\rceil,\qquad P=\pi^a,\qquad
  16n+e\Le m=ae<16n+2e.
\end{equation}
At this precision abbreviate $F_i(P)$ to $F_i$. Following
\citet[Section~3]{YZ}, for $z\in\mathbb F_p^r$ write
\begin{equation}\label{eq:derivatives}
  D_i=(F_i)_Y\prod_{j\ne i}F_j\bmod P,\qquad
  D(z;P)=\sum_{i=1}^r z_iD_i\bmod P.
\end{equation}
Subscripts on polynomials denote partial derivatives.
We identify polynomials of $Y$-degree below $n$ with their vectors
of coefficients in increasing degree order.

\begin{lemma}\label{lem:derivatives}
For each block $C$ of $g$ and every local index $i$ we have
\begin{equation}\label{eq:component}
  \sum_{j\in C}D_j\equiv (f/g)g_Y\pmod P,\qquad
  D(z;P)\equiv z_i f_Y\pmod{(P,F_i)}.
\end{equation}
If $z\in W$, the representative $D(z;P)$ has total degree less
than $n$.
\end{lemma}

\begin{proof}
Differentiate \eqref{eq:block} in $Y$ and multiply by the complementary
product. On the component of $F_i$ only the $i$-th term of the product
derivative in \eqref{eq:lift} survives. For $z\in W$ the sum is a
linear combination of the block sums. Their representatives
$(f/g)g_Y$ have total degree below $n<m$.
\end{proof}

\subsection{One pairing per local factor}
For a vector $u$ of $n$ polynomials in $T$ of degree below $m$,
use the moments
\begin{equation}\label{eq:moments}
  \theta_j(u,z)=[T^{-1-j}]\frac{\langle u,D(z;P)\rangle}{P},
  \qquad j\Ge0.
\end{equation}
We take Laurent coefficients at infinity. Reducing the numerator
modulo $P$ only changes the polynomial part.

\begin{lemma}\label{lem:projection}
For fixed $u$, the first $6r$ moments as linear forms in $z$ can
be computed from the lifted tree in $\widetilde O(mn\log q)$
bit operations.
\end{lemma}

\begin{proof}
Use the transposed product tree of \citet[Lemma~3.3]{YZ} over
$L[T]/(P)$. Give the root the functional with weights $u$. At a
child, first multiply its argument by the sibling product and then
apply the parent functional. For parent weights $a_j$ and sibling
coefficients $b_k$ the child weights are $\sum_k a_{j+k}b_k$,
obtained by one reversed convolution. At leaf $i$ apply the resulting
functional to $(F_i)_Y$. The sibling products on the path give
exactly the other factors in \eqref{eq:derivatives}.

At each depth the degrees sum to at most $n$. Each of the $r$ resulting
residues gives its whole column of moments by reversed series division
by $P$ at infinity. Since $6r<m$, the divisions fit the same bound.
\end{proof}

Choose the entries of $u$ independently and uniformly among
polynomials of degree less than $m-n-r$. The first test is
\begin{equation}\label{eq:first}
  \theta_j(u,z)=0,\qquad 0\Le j<r.
\end{equation}
Its matrix has $r$ rows over $L$. We take solutions over
$\mathbb F_p$ throughout.

\begin{lemma}\label{lem:denominator}
Every $z\in W$ passes \eqref{eq:first}. For fixed $z$, consider
the $L$-linear map from the allowed weights $u$ to the $r$ moments.
If its rank is $r$, the probability of passing is $q^{-r}$.
Otherwise there are $0\ne\Delta\in L[T]$ and $A\in L[T,Y]$ with
\begin{equation}\label{eq:denominator}
  \Delta D(z;P)\equiv A\pmod P,\qquad
  \ell=\deg\Delta<r,\qquad \deg_T A<n+r,\qquad \deg_Y A<n.
\end{equation}
\end{lemma}

\begin{proof}
For $z\in W$ the numerator in \eqref{eq:moments} has degree at most
$m-r-2$ by Lemma~\ref{lem:derivatives}. Thus all tested moments
vanish. A surjective map sends uniform weights to the uniform
distribution on $L^r$.

In the remaining case take the coefficients of a nonzero dependence
among the forms in $u$ as the coefficients of $\Delta$ in increasing
order. Put $A=\Delta D(z;P)\bmod P$. Then
$[T^{-1}](\langle u,A\rangle/P)=0$ for every allowed $u$.
Setting a single entry of $u$ to
$T^i$ for $0\Le i<m-n-r$ shows that the first $m-n-r$ negative
coefficients of $([Y^k]A)/P$ vanish for every $k<n$. A nonzero
numerator of degree $v$ has leading exponent $v-m$ after division.
Hence $v<n+r$.
\end{proof}

The relation \eqref{eq:denominator} depends only on $z$ and the
lifted factors. The algorithm need not find it. Put $B=\Delta f_Y$.
Since $f$ has a regular fiber, $B$ is invertible in $L(T)[Y]/(f)$.
For every root $\alpha$ of $\pi$ the $n$ simple roots of
$f(\alpha,Y)$ lift uniquely to branches $Y=\phi(T)$ over
$\overline L[[T-\alpha]]$ by Lemma~\ref{lem:lift}.
On the branch of local index $i$, \eqref{eq:component} gives
\begin{equation}\label{eq:branch}
  A(T,\phi(T))-z_iB(T,\phi(T))\equiv0\pmod{(T-\alpha)^a}.
\end{equation}
Here the map $T\bmod\pi\mapsto\alpha$ identifies the residual
indices. Since $f_Y$ is a unit there and
$\operatorname{ord}_\alpha\Delta\Le(r-1)/e<a$, the quotient
$A/B$ is regular on this branch with value $z_i$.

\subsection{Large characteristic}
\begin{lemma}\label{lem:tangent}
If $p>3n^2$, every $z$ satisfying \eqref{eq:denominator} belongs to
$W$.
\end{lemma}

\begin{proof}
Consider the tangent derivation and the numerator of the derivative
of $A/B$,
\begin{equation*}
  \mathcal D=f_Y\partial_T-f_T\partial_Y,\qquad
  H=B\mathcal D A-A\mathcal D B.
\end{equation*}
We have $\deg A\Le2n+r-2$, $\deg B\Le2n-2$ and $\deg H<6n$.
On a branch, $\mathcal D$ acts as $f_Y$ times differentiation in
$T$. Replacing $A$ by $A-z_iB$ leaves $H$ unchanged. Thus
\eqref{eq:branch} gives order at least $a-1$ for $H$ on each branch.

Divide $H$ by $f$ in $Y$. At every $\alpha$ the Vandermonde matrix
of the branches is invertible over $\overline L[[T-\alpha]]$
because their constant terms are distinct. Each coefficient of the
remainder is therefore divisible by $(T-\alpha)^{a-1}$ for every
$\alpha$, hence by $\pi^{a-1}$. Its degree is below $6n$ by monic
division. Since $e(a-1)\Ge16n$, the remainder vanishes.

The derivative of $A/B$ on each branch is zero. Its series has
constant term $z_i$ and all its positive exponents are multiples
of $p$. Consequently $A-z_iB$ has order at least $p$ on that
branch. Let $g$ be the monic irreducible factor of $f$ over $L$
containing the branch. If $g$ did not divide $A-z_iB$, the
resultant would be nonzero of degree at most $3n^2$ by
Lemma~\ref{lem:resultant}. As a product over the branches of $g$
it has order at least $p$ at $\alpha$, a contradiction.
Thus $A/B=z_i$ on $g$. All indices in each block have the same
coordinate.
\end{proof}

%% file: Paper/sections/04-recombination.tex
\section{Recombination in small characteristic}\label{sec:recombination}
Suppose $q>(n+2)^{100}$. For $p\Le3n^2$ a derivative can vanish
on a nonconstant $p$-th power of small degree. Instead we use the
fact that a root of $x^p=x$ in any field of characteristic $p$
belongs to the prime field. We must test this condition using the
lifted data, without knowing $\Delta$ in \eqref{eq:denominator}.

For example, over a field of characteristic $17$ take
$f=Y^{17}-Y-T$ and $\pi=T$. This polynomial is irreducible
since it is linear and monic up to sign in $T$. Its $17$ branches
modulo $T^{273}$ are $Y=i-T-T^{17}$ for $i\in\mathbb F_{17}$.
For $z_i=i$, evaluation on these branches in \eqref{eq:component}
gives $D(z;P)=-(Y+T+T^{17})$ by interpolation. Thus the numerator
in \eqref{eq:moments} has degree at most $m-r-1$ for every allowed
$u$. All $r$ moments vanish although $z$ is nonconstant on the
single block.

\subsection{Additional fibers}
Take $s=6r$ independent uniform points $\tau_1,\ldots,\tau_s\in L$,
conditioned on distinctness and regularity of all the fibers.
Write $Z=\prod_{j=1}^s(T-\tau_j)$. Independently draw a uniform
$b_j$ in each algebra $L[Y]/(f(\tau_j,Y))$. With the trace to $L$
on this algebra set
\begin{equation}\label{eq:traces}
  \mu_j(H)=\operatorname{Tr}(b_j H/f_Y),\qquad
  \nu_j(H)=\operatorname{Tr}(b_j^p H/f_Y).
\end{equation}
The derivative is evaluated on the corresponding fiber and is a unit
there. The new choices are independent of the weights in
\eqref{eq:first}.

Interpolate a vector $I_\mu$ of $n$ polynomials in $T$, each of
degree below $s$, by prescribing
\begin{equation*}
  \langle I_\mu(\tau_j),H\rangle=Z'(\tau_j)\mu_j(H)
  \qquad(\deg H<n,\ H\in L[Y]).
\end{equation*}
It suffices to take $H=1,Y,\ldots,Y^{n-1}$. Let $u_\mu$ be the
polynomial part of $P I_\mu/Z$ at infinity, entry by entry. Its
entries have degree below $m$. Define an $s$ by $r$ matrix $H_\mu$
over $L$ by the invertible Vandermonde system
\begin{equation}\label{eq:vandermonde}
  \sum_{j=1}^s\tau_j^k(H_\mu z)_j=\theta_k(u_\mu,z),
  \qquad 0\Le k<s.
\end{equation}
Use $\nu$ similarly to obtain $H_\nu$.
A superscript $[p]$ denotes entrywise $p$-th powers. Our second
test is
\begin{equation}\label{eq:second}
  (H_\nu-H_\mu^{[p]})z=0.
\end{equation}

\begin{lemma}\label{lem:transfer}
For $z,\Delta,A,\ell$ as in \eqref{eq:denominator}, put
\begin{equation*}
  U=\ker(\tau_j^k)_{0\Le k<s-\ell,\ 1\Le j\Le s}\subseteq L^s.
\end{equation*}
Then $\dim_L U=\ell$ and
\begin{equation}\label{eq:transfer}
  \bigl(\Delta(\tau_j)(H_\mu z)_j-\mu_j(A(\tau_j,Y))\bigr)_{j=1}^s
     \in U.
\end{equation}
The same holds for $\nu$. In particular $W$ satisfies \eqref{eq:second}.
\end{lemma}

\begin{proof}
Distinctness gives the dimension. For $0\Le k<s-\ell$, combine
the equations in \eqref{eq:vandermonde} starting at $k$ with the
successive coefficients of $\Delta$. The left side becomes
$\sum_j\tau_j^k\Delta(\tau_j)(H_\mu z)_j$. By \eqref{eq:moments}
and \eqref{eq:denominator} the right side is
\begin{equation*}
  [T^{-1}]\frac{T^k\langle u_\mu,A\rangle}{P}
    =[T^{-1}]\frac{T^k\langle I_\mu,A\rangle}{Z}
    =\sum_{j=1}^s\tau_j^k\mu_j(A(\tau_j,Y)).
\end{equation*}
Indeed, $P I_\mu-Zu_\mu$ has degree below $s$ entrywise. Thus
$I_\mu/Z-u_\mu/P$ starts at exponent at most $-m-1$, whereas
$\deg_T(T^k A)<n+7r<m$. This gives the first equality even when
$Z$ and $P$ share a root. The second follows by partial fractions.
The calculation with $\nu$ is identical.

If $z\in W$, take $\Delta=1$ and $A=D(z;P)$, so that $U=0$.
At every simple root on a regular fiber, $A/f_Y$ takes the
coordinate of the corresponding block by \eqref{eq:component} and
the degree bound of Lemma~\ref{lem:derivatives}. Hence it is fixed
by the $p$-th power map. Since trace commutes with $p$-th powers,
$(H_\nu z)_j=(H_\mu z)_j^p$. The entries of $z$ belong to
$\mathbb F_p$, giving \eqref{eq:second}.
\end{proof}

\begin{lemma}\label{lem:false}
Let $p\Le3n^2$. Each fixed $z\notin W$ satisfying
\eqref{eq:denominator} passes \eqref{eq:second}
with probability at most
\begin{equation*}
  2q^{2r-s}(1+6pn)^s.
\end{equation*}
\end{lemma}

\begin{proof}
Fix $\Delta,A$ before sampling the additional points and the $b_j$.
In $L(T)[Y]/(f)$ put $\rho=A/B$, with $B=\Delta f_Y$.
If $\rho^p=\rho$, its image in each field component belongs to
$\mathbb F_p$. The value on each branch in \eqref{eq:branch}
would make $z$ constant on every block. Thus the remainder of
$A^p-AB^{p-1}$ modulo $f$ is nonzero. Monic division bounds its
total degree by $3pn$. Exclude the zeros of $\Delta$ and of one
nonzero coefficient of the remainder in $Y$. There are at most
$6pn$ excluded points. At each remaining regular fiber the image
of $\rho-\rho^p$ is nonzero.

Condition on the distinct regular points. Put
$\lambda_j=\Delta(\tau_j)$ and $\Lambda=\operatorname{diag}(\lambda_j)$.
By \eqref{eq:transfer} we have
\begin{equation*}
  a_\mu=\bigl(\mu_j(A(\tau_j,Y))\bigr)_j,\qquad
  E_\mu=\Lambda H_\mu z-a_\mu\in U.
\end{equation*}
Define $a_\nu,E_\nu$ in the same way. If \eqref{eq:second} holds, then
$H_\nu z=(H_\mu z)^{[p]}$ since $z$ has entries in $\mathbb F_p$.
Eliminating these two vectors gives
\begin{equation*}
  \Lambda^p a_\nu-\Lambda a_\mu^{[p]}
  =-\Lambda^p E_\nu+\Lambda E_\mu^{[p]}
  \in\Lambda^p U+\Lambda U^{[p]}.
\end{equation*}
The identity holds even at zeros of $\Delta$.
This space is independent of the $b_j$ and has dimension at most
$2\ell$. Here $U^{[p]}$ is an $L$-space since $L$ is perfect.
At each unexcluded point the entry on the left is
\begin{equation*}
  \lambda_j^{p+1}\operatorname{Tr}
       \bigl(b_j^p(\rho-\rho^p)\bigr).
\end{equation*}
The $p$-th power map permutes the finite product
of fields. The trace pairing is nondegenerate, since it becomes
the ordinary dot product on splitting the algebra. These entries
are therefore independent and uniform in $L$.

If $v$ points are excluded, projection onto the remaining coordinates
bounds the conditional probability by $q^{2\ell-s+v}$. Before
conditioning, independence gives $\mathbb E q^v\Le(1+6pn)^s$.
By Lemma~\ref{lem:resultant} the resultant of $f,f_Y$ is nonzero
of degree at most $n^2$, so the probability of a collision or an
irregular point is at most
$(\binom{s}{2}+sn^2)/q<1/2$. Conditioning costs a factor at most
two. Since $\ell<r$, the result follows.
\end{proof}

\subsection{Solving the equations}
\begin{proposition}\label{prop:kernel}
Let $V$ be the solution space over $\mathbb F_p$ of
\eqref{eq:first} and, when $p\Le3n^2$, also \eqref{eq:second}.
Then $W\subseteq V$, and $V=W$ with probability at least $3/4$.
Given the lifted tree, a basis of $V$ costs
$\widetilde O((mn+r^\omega)\log q)$ bits in expectation.
\end{proposition}

\begin{proof}
Lemmas~\ref{lem:denominator} and~\ref{lem:transfer} give containment.
For vectors of full rank in Lemma~\ref{lem:denominator}, failure
of the first test to exclude a vector is invariant under nonzero
prime field scaling. Sum over the lines in $\mathbb F_p^r$ to bound
the probability of any such failure by
\begin{equation*}
  \frac{p^r-1}{(p-1)q^r}
    \Le\min\biggl\{\frac1{p-1},\biggl(\frac pq\biggr)^r\biggr\}
    <\frac18.
\end{equation*}
Use the first for $p\Ge11$, the second otherwise. For
deficient rank, Lemma~\ref{lem:tangent} suffices when $p>3n^2$.
For $p\Le3n^2$, sum Lemma~\ref{lem:false} over at most $p^r$
vectors. With $s=6r$ the probability is at most
\begin{equation*}
  2\biggl(\frac{p(1+6pn)^6}{q^4}\biggr)^r<\frac18.
\end{equation*}

Lemma~\ref{lem:projection} supplies the first matrix.
When the second test is needed, evaluate the coefficients of $f$ at
all the points and check regularity by univariate gcds. Fewer than
two batches are needed in expectation. On each fiber compute
$f_Y^{-1}$ by extended gcd and $b_j^p$ by binary powering, using
$O(\log(n+2))$ modular products for the latter. For a monic squarefree
fiber polynomial $a$ and any multiplier $b$, partial fractions give
\begin{equation*}
  \operatorname{Tr}(bH)=[Y^{-1}]
        \frac{(b a'\bmod a)H}{a}.
\end{equation*}
Indeed the residues at the roots are the values of $bH$.
Thus one series division supplies the values on all $n$ monomials.
Apply this to both multipliers in \eqref{eq:traces}.
Interpolate and divide to get $u_\mu,u_\nu$, then use
Lemma~\ref{lem:projection} twice.

To invert \eqref{eq:vandermonde} for a column of moments $c_k$,
take the polynomial part of $Z\sum_{k=0}^{s-1}c_k T^{-1-k}$.
Its value at $\tau_j$ divided by $Z'(\tau_j)$ gives the desired
entry, again by partial fractions. Together with the entrywise
powers these steps cost $\widetilde O(mn\log q)$ bits.

Expand the equations in the prime field basis. Process the resulting
$O(r[L:\mathbb F_p])$ rows in blocks of at most $r$. Start with the
identity as a column basis of the current solutions. Multiply each
block by that basis, take the kernel of the product, and multiply
the basis by the resulting kernel basis. If the current dimension is
$v<r$, pad with $r-v$ zero columns and impose equations setting the
extra variables to zero. Lemma~\ref{lem:kernel} gives
$\widetilde O(r^\omega\log p)$ bits per block, proving the claim.
\end{proof}

\input{algorithms/recombine}

\begin{proposition}\label{prop:combine}
Given a factored regular fiber of degree $e$ of a monic polynomial
$f$ of full $Y$-degree $n\Ge1$ over $L$, with $q>(n+2)^{100}$,
Algorithm~\ref{alg:recombine} finds all monic irreducible factors
of $f$ over $L$ in expected bit time
\begin{equation}\label{eq:combine}
  \widetilde O\bigl((n^2+en+r^\omega)\log q\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemmas~\ref{lem:lift} and~\ref{lem:certificate}. By
Proposition~\ref{prop:kernel}, independent trials on this same
tree require at most $4/3$ iterations in expectation. The cost
follows from \eqref{eq:precision}, including the initial reduction
of $f$. The term $en$ allows $e>n$.
\end{proof}

%% file: Paper/algorithms/recombine.tex
\begin{algorithm}[!htbp]
\caption{Recombination on a regular fiber}\label{alg:recombine}
\Fn{\FRecombine{$f,\pi,(F_i(\pi))_{i=1}^r$}}{
  $n\gets\deg_Y f$, \quad $e\gets\deg\pi$\;
  Lift the product tree to $P$ in \eqref{eq:precision} by Lemma~\ref{lem:lift}\;
  \While{\KwTrue}{
    Draw $u$ and form the equations in \eqref{eq:first}\;
    \If{$p\Le 3n^2$}{
      Draw $6r$ distinct regular points and sample each $b_j$ independently as in \eqref{eq:traces}\;
      Add the equations in \eqref{eq:second}\;
    }
    Compute a basis of the common kernel over $\mathbb F_p$\;
    Group equal columns of the basis written as rows\;
    Form the products $g_C$ modulo $P$ as in Lemma~\ref{lem:certificate}\;
    \lIf{$\deg g_C=\deg_Y g_C$ for every group $C$}{\KwRet the list of $g_C$}
  }
}
\end{algorithm}

%% file: Paper/sections/05-shear.tex
\section{A cubic change of coordinates}\label{sec:shear}
To control $r$ in \eqref{eq:combine}, we vary the fiber of a
polynomial obtained by a cubic change of coordinates.
\citet[Corollary~1.1 and Proposition~6.1]{Entin} studies factorization
statistics under substitution of random polynomials, including cubics.
Here the three nonconstant coefficients are chosen in $L$. Only the
constant term of the substitution may range over a larger field.
We need a degree bound for the exceptional triples in $L^3$.

Let $H$ be squarefree of total degree $h\Ge1$ over $L$. Choose a
uniform vector in $L^2$ as the $X$-direction, rejecting zero, and
complete it to a basis. Denote the polynomial in these coordinates
by $H(X,Y)$. We call the irreducible factors over $\overline L$
the geometric factors. Independently choose $c_1,c_2,c_3$ uniformly
in $L$ and set
\begin{equation}\label{eq:shear}
  G(Y)=c_1Y+c_2Y^2+c_3Y^3,\qquad X=T+G(Y).
\end{equation}
Require $\deg_X H=h$ and $c_3\ne0$. Write $f$ for the transform
of $H$ scaled to be monic in $Y$. A geometric factor $g$ of degree
$a$ has $\deg_X g=a$. Only its term in $X^a$ contributes degree
$3a$ after substitution, giving a nonzero multiple of $Y^{3a}$.
Thus $f$ has total degree and $Y$-degree $3h$. The substitution is
invertible and preserves all factorizations.

A direction is regular if each $g$ has full $X$-degree and $g_X\ne0$.
The highest homogeneous part of $H$ excludes a fraction at most
$h/q$ of directions. Each geometric factor has a nonzero partial
derivative, since otherwise it would be a $p$-th power. Its vanishing
directional derivative imposes at least one nonzero linear equation.
Thus the probability of an irregular direction or $c_3=0$ is at
most $(2h+1)/q$. Only full degree and $c_3\ne0$ are checked here.

\subsection{Critical values}
Fix a regular direction and scale $H$ and its geometric factors to
be monic in $X$. For a point $A=(x,y)$ of $g=0$ at which $H_X(A)\ne0$
write the local solution as
\begin{equation*}
  X=x+\alpha_A(Y-y)+\beta_A(Y-y)^2+\cdots.
\end{equation*}
If $g_{ij}$ is the coefficient of $U^iV^j$ in $g(x+U,y+V)$, then
\begin{equation*}
  \alpha_A=-g_{01}/g_{10},\qquad
  \beta_A=-(g_{20}\alpha_A^2+g_{11}\alpha_A+g_{02})/g_{10}.
\end{equation*}
No division by two occurs. Both coefficients have a common
denominator $g_X(A)^3$ and numerator degrees $O(h)$ in $x,y$.
The function $T=X-G(Y)$ is critical at $A$ if $G'(y)=\alpha_A$.
It then has order two after subtracting its value at $A$ precisely
when $c_2+3c_3y\ne\beta_A$.

\begin{lemma}\label{lem:critical}
For a fixed $g$, except with probability $O(h^3/q)$, its transform
is separable in $Y$ and there is a critical point $A$ on $g=0$
with $H_X(A)\ne0$. Both assertions also hold for independent
indeterminates $c_1,c_2,c_3$ over $\overline L$, with points taken
over an algebraic closure of the new constant field.
\end{lemma}

\begin{proof}
In the function field of $g=0$ consider
\begin{equation*}
  u=-g_Y/g_X-2c_2Y-3c_3Y^2.
\end{equation*}
Here $Y$ is transcendental over $\overline L$ and at least one of
$2,3$ is nonzero. Modulo constants the linear map from $(c_2,c_3)$
to $2c_2Y+3c_3Y^2$ is nonzero. The choices making $u$ constant
therefore have probability at most $1/q$. Also discard $c_3=0$.
For any remaining pair the $Y$ derivative after the substitution
is $g_X(c_1-u)$ on the curve. It is nonzero. Since the transform
is irreducible with constant leading coefficient in $Y$, it is
separable over $\overline L(T)$.

The resultant $\delta=\operatorname{Res}_X(H,H_X)$ is nonzero
by regularity and has degree at most $h(h-1)$ by
Lemma~\ref{lem:resultant}. Form
\begin{equation*}
  R(Y,Z)=\operatorname{Res}_X
     \bigl(g,g_Y+(Z+2c_2Y+3c_3Y^2)g_X\bigr).
\end{equation*}
Its degree in $Z$ is $a$, with leading coefficient
$\operatorname{Res}_X(g,g_X)\ne0$. Also $R(Y,u)=0$ in the function
field. Remove the common factor in $\overline L[Y]$ of its
coefficients in $Z$. The resulting polynomial still vanishes at
$u$, so it has positive $Y$-degree since $u$ is nonconstant.
At every $y$ its specialization is a nonzero polynomial in $Z$.

Exclude the zeros in $Z$ of its leading coefficient in $Y$ and of
its specializations at all roots of $\delta$. This excludes at most
$a(1+h(h-1))$ choices of $c_1$. For any remaining choice there is
a root $y$ with $\delta(y)\ne0$ and $R(y,c_1)=0$. As $g$ is monic
in $X$, the two arguments of the resultant have a common root $x$.
The point $(x,y)$ has the desired properties. The same argument
works with $c_2,c_3$ independent indeterminates, followed by the
indeterminate $c_1$.
\end{proof}

\begin{lemma}\label{lem:transposition}
For a fixed regular direction, except with probability $O(h^8/q)$,
$f$ is separable in $Y$ and the Galois group of its splitting field
over $\overline L(T)$ contains, for each geometric factor, a
transposition of two of its roots fixing all other roots of $f$.
The conclusions hold also for independent $c_1,c_2,c_3$ after
extending the constants to their algebraic closure.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:critical} to at most $h$ factors. Distinct
transforms stay distinct over the rational function field by monicity.
We bound the probability that a critical point $A$ as in the lemma
has higher order or shares its value with another exceptional point.

Order greater than two requires
\begin{equation*}
  c_1+2c_2y+3c_3y^2=\alpha_A,\qquad
  c_2+3c_3y=\beta_A.
\end{equation*}
These equations express $c_1,c_2$ in terms of $A,c_3$.
Suppose a different point $A'=(x',y')$ of $H=0$ has the same value of $T$.
Then $y'\ne y$. If $H_X(A')\ne0$ and $A'$ is critical, we have
\begin{equation*}
  G'(y)=\alpha_A,\qquad G'(y')=\alpha_{A'},\qquad
  G(y)-G(y')=x-x'.
\end{equation*}
These equations determine the three coefficients. In the homogeneous
system $G(Y)-G(y)$ is divisible by both $(Y-y)^2$ and $(Y-y')^2$,
so $G$ is constant and $G(0)=0$.
If $H_X(A')=0$, fix $A'$ and keep only the first and last equations.
Their determinant in $c_1,c_2$ is $-(y-y')^2$, leaving $A,c_3$
free. There are at most $h^3$ such fixed points, since
$\delta(y')=0$ and $H$ is monic in $X$.

In each case the three coefficients are rational functions of two
curve points, or of one point and one scalar. The common denominator
does not vanish on the indicated set. It and the numerators have
degrees $O(h)$. Fix the component of each varying point. Substitute
these expressions into all monomials in the $c_i$ of degree at most
$v$, clearing the $v$-th power of the denominator. Reduce the first
coordinate of each point by its monic component equation. This does
not increase total degree. Even for two points on the same component
we use separate variables. The results have degree $O(hv)$, with
at most two free exponents and at most two exponents below $h$.
The dimension of their span is at most $O(h^2(hv+1)^2)$.
For $v$ a sufficiently large absolute multiple of $h^4$, this
is smaller than $\binom{v+3}{3}$. A dependence gives a nonzero
polynomial of degree $O(h^4)$ in the three coefficients vanishing
on the exceptional set in question. There are at most
$h+h^2+h^4$ choices of components and fixed points. The zero bound
gives $O(h^8/q)$ in all. Independent indeterminates avoid the same
equations.

For each component we now have a critical value $t_0=x-G(y)$ with
one double root $y$ and all other roots simple. Indeed, if $x(Y)$
denotes the local power series solution, formal division writes
$g$ as a unit times $X-x(Y)$. The order of contact with $X=t_0+G(Y)$
therefore gives the multiplicity in the fiber. Write $w=T-t_0$.
Over the algebraically closed constants, lift and divide out all
the simple roots in power series in $w$. The monic quadratic left
over reduces to $(Y-y)^2$. Its value at $y$ has order one in $w$,
since $f_T(t_0,y)$ is a nonzero multiple of $H_X(A)$.
After translation its linear coefficient is divisible by $w$
and its constant coefficient has order one. Thus it is Eisenstein
at $w$. Separability follows separately from that of $f$. The nontrivial
automorphism of this quadratic extension of the Laurent series
field exchanges its two roots and fixes all others. Both roots
belong to the chosen component. Restriction to the field generated
by all the roots over the rational function field gives the desired
transposition, also in characteristic two.
\end{proof}

\subsection{Ordered pairs of roots}
\begin{lemma}\label{lem:generic}
For independent $\mathbf c=(c_1,c_2,c_3)$ the geometric Galois
group of the transformed $g$ is the full symmetric group on $3a$
roots. Here the geometric group is taken over
$\overline{L(\mathbf c)}(T)$.
\end{lemma}

\begin{proof}
First work over $\overline L(\mathbf c,T)$. Two distinct ordered
roots $y,y'$ correspond to points $(x,y),(x',y')$ on $g=0$ with
$T=x-G(y)=x'-G(y')$. On the open set $y\ne y'$, the coefficients
$c_2,c_3$ are free with $c_3\ne0$, and
\begin{equation*}
  c_1=\frac{x-x'-c_2(y^2-y'^2)-c_3(y^3-y'^3)}{y-y'}.
\end{equation*}
The incidence variety is therefore an open subset of the product
of two copies of the geometrically integral curve with the affine
parameter plane. It is integral of dimension four. Its function
field is algebraic over the field generated by $\mathbf c,T$,
since $y,y'$ satisfy the transformed equation and determine $x,x'$.
Thus $\mathbf c,T$ are algebraically independent. The algebra of
ordered distinct roots over their rational function field is a
finite domain, hence a field. By separability it splits into one
copy of the splitting field per ordered pair. An orbit of pairs
would give an idempotent by summing the corresponding coordinate
idempotents. There can only be one orbit.

The subgroup fixing the algebraic closure of the constant field
inside an algebraic closure of $\overline L(\mathbf c,T)$ is normal,
since this field of constants is invariant. Its image on the roots
is the geometric group, by extension of automorphisms. It contains
a transposition by Lemma~\ref{lem:transposition}. Conjugation by
the doubly transitive group gives all transpositions in this normal
subgroup.
\end{proof}

Call a choice of coordinates and cubic \emph{good} if the direction
is regular, $c_3\ne0$, $f$ is separable in $Y$ and the Galois group
over $\overline L(T)$ acts on its roots as the full product of
the symmetric groups for the geometric factors.

\begin{proposition}\label{prop:shear}
The probability of a choice which is not good is $O(h^{15}/q)$.
\end{proposition}

\begin{proof}
Fix a regular direction. We bound the exceptional set for double
transitivity on each individual root set. For a factor $g$ of
degree $a$, start with independent $\mathbf c$. Denote the $3a$
roots by $y_i$ and put $N=3a(3a-1)$. With a new indeterminate $u$
form the polynomial
\begin{equation*}
  R(T,Z)=\lambda^N\prod_{i\ne j}(Z-y_i-u y_j),
  \qquad \lambda=c_3^a.
\end{equation*}
Here $\lambda$ is the leading coefficient after substitution in
the $X$-monic $g$, before normalization in $Y$.

The coefficient of $Z^{N-j}$ before multiplication by $\lambda^N$
is symmetric and homogeneous of degree $j$ in the roots. It is a
polynomial of weighted degree $j$ in their elementary symmetric
functions, with weight $i$ for the $i$-th function. The latter has
degree at most $i$ in $T$ by full $Y$-degree, and denominator
$\lambda$ with numerator of degree at most $a$ in $\mathbf c$.
Thus $R$ is a polynomial in all the variables, of total degree
$N$ in $T,Z$ and degree $O(aN)$ in $\mathbf c$.

The $N$ values $y_i+u y_j$ are distinct. Extending algebraically
closed constants to include $u$ and then taking their algebraic
closure preserves the geometric group. Indeed, a primitive element
of the separable splitting field has a primitive irreducible plane
equation over the original algebraically closed constants after
clearing denominators. This equation stays irreducible on extending
constants, so the splitting field retains its degree. By
Lemma~\ref{lem:generic} the $N$ values form a single orbit.
Since its leading $Z$-coefficient is constant in $T$, $R$ is
absolutely irreducible in $T,Z$ over $\overline L(\mathbf c,u)$.

By the effective Noether forms of \citet[Theorem~7]{Kaltofen},
in arbitrary characteristic there is a form of degree at most
$12N^6$ in the coefficients of a plane polynomial of degree $N$
which vanishes on reducible polynomials over the algebraic closure
and is nonzero on this $R$. After substitution it is a nonzero
polynomial in $\mathbf c,u$. Take a nonzero coefficient in $u$.
Its degree in $\mathbf c$ is
\begin{equation*}
  O(aN^7)=O(a^{15}).
\end{equation*}
For any separable specialization with $c_3\ne0$ where double
transitivity fails, the ordered pairs split into at least two
orbits. With $u$ transcendental, the orbit products
factor $R$ over $\overline L(u,T)$, up to a scalar. By Gauss's
lemma $R$ is then reducible in $T,Z$, so the chosen coefficient
vanishes.

Since the component degrees $a$ sum to $h$, their fifteenth powers
sum to at most $h^{15}$. Sum the zero bounds and include
Lemma~\ref{lem:transposition} and the direction estimate.
This gives the asserted probability. Outside the exceptional set,
the full group acts doubly transitively on each root set by
surjectivity of restriction. Fix one root set. The transposition
from Lemma~\ref{lem:transposition} fixes every root outside this
set. So does each of its conjugates, since the full group preserves
each root set. These conjugates give all transpositions on the
chosen set. Hence the group contains each symmetric group acting
on its own and is their direct product.
\end{proof}

%% file: Paper/sections/06-cycles.tex
\section{Short cycles on a fiber}\label{sec:cycles}
Fix a good choice in Section~\ref{sec:shear}. Let $g$ be one
irreducible factor of $f$ over $L$ and write its monic geometric
factors as $g_i$, with $i$ taken modulo their number $t$.
Order them so that the $q$-power map on coefficients takes $g_i$
to $g_{i+1}$. For $E=\mathbb F_{q^e}$ and $\alpha\in E$, let
$N_k(\alpha)$ be the number of monic irreducible factors of degree
$k$ of $g(\alpha,Y)$ over $E$. Set $N_k(\alpha)=0$ if the whole
fiber $f(\alpha,Y)$ is not squarefree.

A degree $k$ factor contributes $k$ choices of a starting root of
its cycle. Counting ordered $k$-tuples suffices, so the genus bound
need only depend on the degree of this smaller cover.

\subsection{Curves of ordered roots}
\begin{lemma}\label{lem:tuples}
Over $\overline L$ restrict $T$ to the open set of regular fibers
of $f$. For indices $i_0,\ldots,i_{k-1}$ impose
\begin{equation}\label{eq:tuple}
  g_{i_j}(T,y_j)=0\quad(0\Le j<k),\qquad y_j\ne y_l\quad(j\ne l).
\end{equation}
If nonempty, it is a smooth irreducible curve. Its smooth
projective model has genus at most $(3h)^{2k}/2$.
\end{lemma}

\begin{proof}
The set is empty precisely when some index occurs more often than
the degree in $Y$ of its factor. Before imposing the inequalities,
the coordinate algebra is free over the base by monic division in
the separate $y_j$. It injects into its generic fiber. This injection
persists after inverting the differences $y_j-y_l$. Over the
splitting field the generic algebra is a product indexed by allowed
tuples. The full product of symmetric groups acts transitively on
them, since within each root set any ordered selection can be sent
to any other of the same length. The generic algebra is thus a
field. The coordinate algebra is a domain, and the nonzero partial
derivatives in the $y_j$ give smoothness.

Take a constant linear combination of the $y_j$ separating all
tuples in the generic fiber. Each pair excludes at most a proper
linear subspace over the infinite field $\overline L$. The
combination generates the function field over $\overline L(T)$,
since the number of its conjugates equals the number $a$ of tuples.
In particular $a\Le(3h)^k$.

Every root is integral over $\overline L[T]$, and every root divided
by $T$ is integral over $\overline L[1/T]$. For the latter assertion
replace $Y$ by $TY$ in its monic equation and divide by $T$ raised
to the degree of that equation, using full $Y$-degree.
The same two assertions hold for the linear combination and its
conjugates. In its monic minimal polynomial the coefficient of
degree $a-j$ therefore belongs to $\overline L[T]$ and, after
division by $T^j$, to $\overline L[1/T]$, by integral closedness.
Its degree in $T$ is at most $j$. The resulting plane model has
degree $a$. Its arithmetic genus is $(a-1)(a-2)/2$ and normalization
cannot increase the genus \citep[Tags 0BYD and 0CE5]{Stacks}.
This gives the claim.
\end{proof}

\subsection{Counting a prescribed cycle}
\begin{lemma}\label{lem:twist}
Suppose $t\mid ek$. For fixed $i$, there are at most
$q^e+1+(3h)^{2k}q^{e/2}$ choices of a regular $\alpha\in E$
and an ordered tuple of distinct roots satisfying
\begin{equation}\label{eq:cycle}
  g_{i+ej}(\alpha,y_j)=0,\qquad y_j^{q^e}=y_{j+1}
  \qquad(j\bmod k).
\end{equation}
\end{lemma}

\begin{proof}
All the indicated polynomials have coefficients in
$E'=\mathbb F_{q^{ek}}$ by the divisibility hypothesis. For an
$E$-basis $a_0,\ldots,a_{k-1}$ of $E'$ make the linear change
\begin{equation*}
  y_j=\sum_{l=0}^{k-1}a_l^{q^{ej}}v_l,\qquad 0\Le j<k.
\end{equation*}
It is invertible over $E'$. For a power basis this is a Vandermonde
matrix on the distinct conjugates of a generator, and a basis
change acts by an invertible column operation.

Make this substitution in \eqref{eq:tuple} with $i_j=i+ej$.
Coefficient Frobenius over $E$ takes each equation to the next.
Expand the first polynomial as $\sum_l a_l B_l(T,v)$ with the
$B_l$ over $E$. The same invertible matrix shows that the equations
over $\overline L$ are equivalent to $B_l=0$ for all $l$.
The product of the squared differences of the $y_j$ is invariant
under the cyclic permutation, so its nonvanishing is defined over
$E$. The regularity condition is already defined over $L$.

The resulting open curve over $E$ has precisely the desired
$E$-points. Indeed $v_l\in E$ implies the cycle condition.
Conversely, raising the equations for the $y_j$ to the $q^e$-th
power and undoing the row permutation gives the same linear system
for $(v_l^{q^e})_l$ and $(v_l)_l$, so these vectors coincide.
If nonempty over $\overline L$, this curve is smooth and
geometrically irreducible by Lemma~\ref{lem:tuples}. It embeds in
its smooth projective model since $E$ is perfect and normalization
preserves the smooth open set \citep[Tags 0BY1 and 0BY3]{Stacks}.
Apply the Hasse--Weil bound \citep[Corollary~5.7]{Griffon} and the
genus estimate of Lemma~\ref{lem:tuples}. The empty case contributes
zero.
\end{proof}

\begin{proposition}\label{prop:cycles}
For uniform $\alpha\in E$ we have $N_k(\alpha)=0$ if $t\nmid ek$.
Otherwise
\begin{equation}\label{eq:cyclebound}
  \mathbb E N_k(\alpha)
    \Le\frac{t}{k}\bigl(1+q^{-e}+(3h)^{2k}q^{-e/2}\bigr).
\end{equation}
For uniform $\alpha$ of degree $e$ over $L$ and $b\Ge1$ with
$(3h)^{2b}\Le q^{e/2}$, we have
\begin{equation}\label{eq:short}
  \mathbb E\sum_{k=1}^b N_k(\alpha)
     \Le 6\gcd(t,e)(1+\log b).
\end{equation}
The probability of an irregular fiber in the latter sampling
is at most $2(3h)^2/q^e$.
\end{proposition}

\begin{proof}
On a regular fiber the geometric factors have disjoint root sets.
A cycle starting on $g_i$ moves to $g_{i+e}$ under the $q^e$-th
power, so it closes after $k$ steps only if $t\mid ek$.
Each degree $k$ factor gives exactly $k$ tuples in \eqref{eq:cycle}
when summed over starting indices, one per starting root.
Sum Lemma~\ref{lem:twist} over $i$ and divide by $kq^e$.

For $k\Le b$ the parenthesis in \eqref{eq:cyclebound} is at most
three. Only multiples of $t/\gcd(t,e)$ contribute. Summing the
harmonic series gives at most $3\gcd(t,e)(1+\log b)$.
At least half of $E$ has full degree, so restricting to these
elements costs at most a factor two in either expectation.
Apply the same conditioning to the zero bound for the nonzero
resultant of $f,f_Y$ in Lemma~\ref{lem:resultant}.
\end{proof}

A uniform monic irreducible $\pi\in L[T]$ of degree $e$ has exactly
$e$ conjugate roots. The counts and regularity are constant on this
orbit. Thus we can use \eqref{eq:short} with $\alpha=T\bmod\pi$ and
the field $L[T]/(\pi)$, without computing an embedding in a fixed
copy of $E$.

%% file: Paper/sections/07-small.tex
\section{Removing small factors}\label{sec:small}
Let $H$ be squarefree of degree $h\Ge1$ over $L$ and suppose
$q>(3h+2)^{1000}$. Choose the coordinates and cubic as in
Section~\ref{sec:shear}, rejecting the explicit degree failures.
The transformed $f$ has total and $Y$-degree $3h$. Put
\begin{equation}\label{eq:cutoff}
  b=\lceil h^{1/6}\rceil,\qquad
  e=
  \begin{cases}
    1 &\text{if } q\Ge(3h)^{4b},\\
    \text{a uniform integer in }[b,2b) &\text{otherwise}.
  \end{cases}
\end{equation}
Independently of the coordinates, draw a uniform monic irreducible
$\pi\in L[T]$ of degree $e$ and put $\alpha=T\bmod\pi$.
Reject the trial if $f(\alpha,Y)$ is not squarefree. Otherwise
factor this polynomial over $E=L[T]/(\pi)$.
Call a monic irreducible factor of $f$ over $L$ small if its total
degree is at most $b$. We measure smallness after the change of
coordinates.

\subsection{Factoring the fiber}
\begin{lemma}\label{lem:fiber}
The trial through the factorization of the fiber takes expected bit time
\begin{equation}\label{eq:fiber}
  \widetilde O\bigl(h^2\log q+h(\log q)^2\bigr).
\end{equation}
The same bound holds for factoring a regular
linear fiber of degree at most $3h$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:coordinates} for the substitution.
For $e=1$ choose a uniform element of $L$ and use the given basis.
Regularity is a gcd test. In \eqref{eq:univariate} we have
$w=[L:\mathbb F_p]\Le\log q$ and $v\Le3h$, giving \eqref{eq:fiber}.

If $e>1$, then $\log q=O(b\log(h+2))$. Test independent monic
candidates by the criterion in Section~\ref{sec:local}. The expected
number of candidates is at most $2e$, with at most $e$ successive
$q$-th powers and $O(e)$ gcds at length $e$ for each candidate.
This costs $\widetilde O(e^3(\log q)^2)$ bits. Reduce the coefficients
of $f$ modulo $\pi$ and test regularity in $\widetilde O(h^2\log q)$
bits.

Here $w=[E:\mathbb F_p]=O(b^2\log(h+2))$. Find a single prime field
basis by taking powers of a random element and testing independence
as in Lemma~\ref{lem:field}. The elimination and the conversion of
$O(h)$ input and output elements cost
$\widetilde O((w^3+hw^2)\log p)$ expected bits. By
\eqref{eq:univariate} the factorization itself costs at most
\begin{equation*}
  \bigl(h^{1/2+o(1)}+w^{o(1)}+\log p\bigr)
     \widetilde O(he\log q)
     \ \subseteq\ \widetilde O(h^2\log q).
\end{equation*}
All other terms fit this bound since $e<2b$ and $b=O(h^{1/6})$.
The comparison in \eqref{eq:cutoff} uses integers of
$O(b\log(h+2)+\log q)$ bits.
\end{proof}

\subsection{Relations of low total degree}
\begin{lemma}\label{lem:small}
Given the factorization of any regular fiber chosen as in
\eqref{eq:cutoff}, one can recover all small factors and their
blocks in expected $\widetilde O(h^2\log q)$ bit operations.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:lift} at the shorter precision
\begin{equation*}
  P=\pi^{1+\lfloor b^2/e\rfloor},\qquad b^2<\deg P\Le b^2+e.
\end{equation*}
For each $F_i(P)$ look for a nonzero $R\in L[T,Y]$ of least total
degree at most $b$ such that
\begin{equation}\label{eq:relation}
  R\equiv0\pmod{(P,F_i(P))}.
\end{equation}
If the index belongs to a small factor $g$, then $g$ supplies such a
relation by \eqref{eq:block}. The resultant of $g,R$ is divisible
by $P$ by Lemma~\ref{lem:resultant}, but its degree is at most
$b^2$. Thus it vanishes. Since $g$ is irreducible and monic, it
divides $R$. Hence every least-degree relation here is a scalar
multiple of $g$.

Discard indices with no relation and relations without positive
full $Y$-degree. Normalize the remaining relations to be monic and
group the indices returning the same $R$. Keep a group $C$ only if
\begin{equation*}
  R(\alpha,Y)=\prod_{i\in C}F_i(\pi).
\end{equation*}
Every small factor survives with its whole block, since an index
returning $g$ must divide its reduction. The retained polynomials
have disjoint sets of fiber factors and full $Y$-degree. They are
therefore pairwise coprime, and their degrees sum to at most $3h$.

Let $D$ be the gcd of $f$ and their product, made monic in $Y$.
It is exactly the product of the small factors. Indeed, every irreducible divisor of a retained
polynomial has degree at most $b$, and each small factor already
occurs as a retained polynomial by itself. Specialize the gcd and
use a remainder tree on the local factors to select precisely the
corresponding groups. This gives the individual small factors.
Form $f/D$ by one exact division.
The local factors outside these groups give its factored regular
fiber, since $f$ was squarefree modulo $\pi$.

The gcd test is needed even for $b=1$. In characteristic five
take $f=T+Y^3-Y$ and $\pi=T$. Modulo $T^2$ the three roots are
$T,1+2T,4+2T$. Each gives a linear relation passing the fiber
check, yet $f$ is irreducible since it is monic and linear in $T$.

For index $i$, reduce the monomials in \eqref{eq:relation} in order
of increasing total degree, by multiplication in the quotient and
monic division. The resulting matrix has $m_i\deg P$ rows and
$O(b^2)$ columns over $L$. Stop at the first column dependence.
Construction and ordinary elimination including recovery of the
dependence cost in total
\begin{equation*}
  \widetilde O\biggl(\sum_i m_i(\deg P)b^4\log q\biggr)
    =\widetilde O(hb^6\log q)=\widetilde O(h^2\log q).
\end{equation*}
For instance, column elimination needs at most the number of
columns times the number of entries in field operations. If the
matrix is wide it stops after at most one more column than rows.
Sorting the candidates and checking the groups cost
$\widetilde O(h(b^2+eb)\log q)$ bits. The sum of the squared degrees
at each depth of the retained product tree is at most $9h^2$.
Lemmas~\ref{lem:coordinates} and~\ref{lem:lift} cover the gcd and
the initial lift.
\end{proof}

\subsection{The number of remaining local factors}
\begin{lemma}\label{lem:few}
After removing the small factors, reject if the remaining number
$r$ of local factors exceeds $h^{6/7}$. The probability of rejection,
including all earlier failures of the trial, tends to zero uniformly
as $h$ tends to infinity.
\end{lemma}

\begin{proof}
The probability of a bad choice in Proposition~\ref{prop:shear} is
$O(h^{15}/q)$. Fix any good choice. By \eqref{eq:cutoff} we have
$(3h)^{2b}\Le q^{e/2}$. Proposition~\ref{prop:cycles} bounds the
probability of an irregular fiber by $2(3h)^2/q^e$. Give such
fibers count zero. For any one remaining global factor with $t$
geometric factors, \eqref{eq:short} bounds the expected count of
its local factors of degree at most $b$ by
$6\gcd(t,e)(1+\log b)$ at fixed $e$.

For $e=1$ the gcd equals one. For $e$ uniform in $[b,2b)$,
\begin{equation*}
  \mathbb E_e\gcd(t,e)
    \Le\sum_{\substack{j\mid t\\ j<2b}}j\Pr(j\mid e)
    \Le\sum_{\substack{j\mid t\\ j<2b}}(1+j/b)
    \Le3\,\#\{j\Ge1:j\mid t\}.
\end{equation*}
The divisor count is $h^{o(1)}$ uniformly for $t\Le3h$.
Indeed, for any fixed $\epsilon>0$ and all sufficiently large
primes $l$, each exponent $v\Ge0$ satisfies
$v+1\Le2^v\Le l^{\epsilon v}$. For the finitely many smaller
primes the ratios $(v+1)/l^{\epsilon v}$ are bounded.

There are at most $3h/b$ remaining global factors and at most
$3h/b$ local factors of degree greater than $b$ in all. Hence
$\mathbb E r\Le h^{5/6+o(1)}$ for the fixed good choice.
Markov's inequality bounds the additional rejection probability
by $h^{-1/42+o(1)}$. The algorithm checks only the explicit degree,
regularity and count conditions.
\end{proof}

\subsection{Squarefree factorization}
We also use a regular line without the cubic substitution. A uniform
$Y$-direction preserves full degree and gives each geometric factor
a nonzero $Y$ derivative except with probability $2h/q$ or less, by
the direction estimate in Section~\ref{sec:shear}. In these coordinates
the resultant in $Y$ with the derivative is nonzero of degree at most
$h^2$. A random translation in the other variable therefore gives
a regular fiber at $T=0$ except with further probability at most
$h^2/q$. Test just the degree and the univariate gcd on the line.
Repeat until they pass. This costs $\widetilde O(h^2\log q)$
expected bits by Lemma~\ref{lem:coordinates}.

\input{algorithms/squarefree}

\begin{proposition}\label{prop:squarefree}
For squarefree $H$ of degree $h\Ge1$ over $L$ with
$q>(3h+2)^{1000}$, Algorithm~\ref{alg:squarefree} gives its complete
factorization over $L$ in expected bit time \eqref{eq:fiber}.
\end{proposition}

\begin{proof}
Every successful change of coordinates is an automorphism up to
the scalar used in making the polynomial monic. Lemma~\ref{lem:small}
and Proposition~\ref{prop:combine} recover precisely the irreducible
factors in those coordinates. Their degree sum is at most $3h$.
The inverse substitutions and normalizations therefore cost
$\widetilde O(h^2\log q)$ bits by Lemma~\ref{lem:coordinates}.
The original leading coefficient restores the scalar.

In the cubic case write $n$ for the residual degree. For $n>0$ we
have $n\Le3h$, $e<2b$ and $r\Le h^{6/7}$. By \eqref{eq:omega},
$r^\omega\Le h^2$, so \eqref{eq:combine} costs
$\widetilde O(h^2\log q)$ bits. In the linear case $r\Le h$ and
the additional cost $\widetilde O(h^\omega\log q)$ is weighted by
$1/(h+1)$. Together with Lemmas~\ref{lem:fiber} and~\ref{lem:small}
this gives \eqref{eq:fiber} per attempt in expectation.

By Lemma~\ref{lem:few} the probability of success tends uniformly
to one. For the remaining finitely many degrees it is bounded below
by the probability of selecting the linear case. The event of reaching an attempt depends only on earlier attempts.
Summing the expected costs over the geometric series therefore
divides the mean cost of one attempt by its success probability,
even if a successful attempt costs more than a failed one.
No effective threshold for $h$ is needed. The integer comparisons for the cutoffs
use sixth and seventh powers.
\end{proof}

%% file: Paper/algorithms/squarefree.tex
\begin{algorithm}[!htbp]
\caption{Squarefree factorization over the working field}\label{alg:squarefree}
\Fn{\FSquarefree{$H$}}{
  $h\gets\deg H$\;
  \While{\KwTrue}{
    Draw a uniform integer $j$ from $0$ through $h$\;
    \eIf{$j=0$}{
      Choose a regular line, make $f$ monic and factor $f(0,Y)$ over $L$\;
      Apply \FRecombine to this fiber with $\pi=T$\;
    }{
      Choose coordinates and $G$ as in \eqref{eq:shear}\;
      \lIf{the direction is zero, $\deg_X H<h$ or $c_3=0$}{\KwContinue}
      Form the monic transform $f$ and draw $\pi$ with degree given by \eqref{eq:cutoff}\;
      \lIf{the fiber is not regular}{\KwContinue}
      Factor $f\bmod\pi$ over $L[T]/(\pi)$\;
      Remove all small factors and their blocks by Lemma~\ref{lem:small}\;
      \lIf{the remaining count exceeds $h^{6/7}$}{\KwContinue}
      \lIf{the residual degree is positive}{apply \FRecombine to the residual fiber}
    }
    Undo the changes of variables and normalize every recovered factor\;
    \KwRet the factors and the original leading coefficient of $H$\;
  }
}
\end{algorithm}

%% file: Paper/sections/08-factorization.tex
\section{Multiplicities and the ground field}\label{sec:factorization}
Over $L$ we read one base $p$ digit of every multiplicity at a time.
Each nonterminal layer takes one polynomial $p$-th root.
A zero digit for every factor gives a layer with no squarefree
factorization. We first account for the cost of these roots when
the power basis is long.

\subsection{Extracting roots}
Write $L=\mathbb F_p[\xi]$ with $w=[L:\mathbb F_p]$. Compute
$\eta=\xi^{p^{w-1}}$ once by binary powering, at a cost of
$\widetilde O((\log q)^2)$ bits. Over the prime field no preparation
is needed. For an element $u(\xi)$ write
\begin{equation}\label{eq:root}
  u(\xi)=\sum_{j=0}^{p-1}\xi^j u_j(\xi^p),\qquad
  u(\xi)^{1/p}=\sum_{j=0}^{p-1}\eta^j u_j(\xi).
\end{equation}
The coefficients of the $u_j$ are obtained by separating exponents
modulo $p$. Horner evaluation costs $\widetilde O(p\log q)$ bits.
In a nonconstant polynomial $p$-th power of total degree at most
$h$ we have $p\Le h$. Only $O((h/p)^2)$ positions can contribute.
Dividing the exponents by $p$ and taking coefficient roots therefore
costs $\widetilde O(h^2\log q)$ bits including a scan of the full
table, after the one preparation.

\subsection{One digit of each multiplicity}
\begin{proposition}\label{prop:digits}
A polynomial of degree $h\Ge1$ over $L$ with $q>(3h+2)^{1000}$
can be factored with all its multiplicities in expected bit time
$\widetilde O(h^2\log q+h(\log q)^2)$.
\end{proposition}

\begin{proof}
Set aside the leading coefficient and denote the normalized input
by $H$. Compute
\begin{equation}\label{eq:digits}
  B=\gcd(H,H_X,H_Y),\qquad R=H/B.
\end{equation}
Let $g$ range over the normalized irreducible factors of $H$.
If $g$ has multiplicity $e_g$ in $H$, its multiplicity
in $B$ is $e_g-1$ when $p\nmid e_g$ and $e_g$ otherwise. Indeed,
some partial derivative of $g$ is nonzero and has smaller degree
than $g$. Differentiating $H$ gives the assertion. Thus $R$ is
the squarefree product of those $g$ whose lowest base $p$ digit
is nonzero.

If $R$ is nonconstant, factor it by
Proposition~\ref{prop:squarefree}. Choose a regular line for $R$
as in Section~\ref{sec:small}. Use the same coordinates $(T,Y)$ for
$H,B,R$ and the factors, retaining their scalars. In these coordinates
$Q=H_Y/B$ is a polynomial, since the directional derivative is a
linear combination of the original derivatives. For every $g\mid R$,
\begin{equation*}
  Q=\frac{R H_Y}{H}\equiv e_g R_Y\pmod g.
\end{equation*}
To see this, expand the logarithmic derivative of $H$. Terms with
$p\mid e_g$ vanish, and after multiplying by $R$ all terms except
that of the factor under consideration vanish modulo that factor.
On the line $T=0$ compute
\begin{equation}\label{eq:line}
  Q(0,Y)R_Y(0,Y)^{-1}\bmod R(0,Y).
\end{equation}
The inverse exists by regularity. Reduce this polynomial modulo
every $g(0,Y)$ by a remainder tree. All these moduli have positive
degree. The remainders are constants in $\mathbb F_p$, so the given
power basis supplies their integer representatives $j_g$ in $[1,p)$.

Return to the normalized factors in the original coordinates.
Divide $H$ by $\prod_{g\mid R}g^{j_g}$, using the empty product for
$R=1$. The quotient is a normalized $p$-th power. If it is nonconstant,
extract its root by \eqref{eq:root} and recurse on the root. Multiply
the returned multiplicities by $p$ and add the recorded digits at
equal factors, using zero for absent digits.

At a given degree $h$, the work outside squarefree factorization
and the one root preparation costs $\widetilde O(h^2\log q)$ bits.
For the gcds, exact divisions and coordinate changes use
Lemma~\ref{lem:coordinates}. The powers and balanced products fit
the bound since $\sum_{g\mid R}j_g\deg g\Le h$. Lists can be sorted
by degree and then by coefficients with only logarithmic overhead.
The degree decreases at least by a factor of two with each root.
Summing the costs and applying Proposition~\ref{prop:squarefree}
proves the claim.
\end{proof}

\subsection{Descent}
\input{algorithms/factor}
\begin{proof}[Proof of Theorem~\ref{thm:factor}]
Apply Lemma~\ref{lem:field} with $h=d$. This gives
$\log q=\widetilde O(M)$. Use Proposition~\ref{prop:digits} over
$L$, as in Algorithm~\ref{alg:factor}. When $L=K$ the answer is
already in the required representation.

Otherwise the degrees and element lengths of both fields are
polylogarithmic in $d+2$. Apply coefficient $|K|$-th powers to
the normalized factors over $L$ and match the images by sorting.
Multiplicity is constant on each orbit. Its product is a normalized
irreducible factor over $K$, since any proper factor over $K$
would give a nonempty proper invariant subset of the orbit. Unique
factorization shows that these are all the required factors.

Compute the products by balanced trees and use the inverse inclusion
on their coefficients. The sum of the factor degrees is at most $d$,
so all field conversions, orbit computations and products together
cost $\widetilde O(d^2)$ bits in this case. Restore the original
leading coefficient. The expected cost is
\begin{equation*}
  \widetilde O\bigl(d^2M+dM^2\bigr)
    =\widetilde O\bigl(dM\max\{d,M\}\bigr),
\end{equation*}
as required in \eqref{eq:main}. All trials either certify the
required result or retry, and the finite expected cost implies
almost sure termination.
\end{proof}

\subsection{The contribution of univariate factorization}
When the field is large enough, all the univariate factorizations
can take place in the given field. Let $U_K(v)$ be a nondecreasing
bound on the worst-case expected bit cost of a Las Vegas algorithm
for complete univariate factorization over $K$ up to degree $v$.

\begin{corollary}\label{cor:univariate}
The expected bit cost of bivariate factorization can be bounded by
\begin{equation}\label{eq:reduction}
  \widetilde O\bigl(d^2M+U_K(3d)\bigr).
\end{equation}
Conversely, univariate factorization through degree $d$ reduces to
one bivariate factorization through degree $d$ and
$\widetilde O(d^2M)$ additional bit operations.
\end{corollary}

\begin{proof}
If $|K|\Le(3d+2)^{1000}$ or $|K|<(3d)^{4\lceil d^{1/6}\rceil}$,
then $M=O(d^{1/6}\log(d+2))$ and Theorem~\ref{thm:factor} suffices.
Otherwise $L=K$ and \eqref{eq:cutoff} always gives $e=1$.
Use the prescribed univariate algorithm for each fiber of degree
at most $3d$. All the work on the fiber outside this call costs
$\widetilde O(h^2 M)$ bits at degree $h$ by the linear case of
Lemma~\ref{lem:fiber}. The remaining steps in
Proposition~\ref{prop:squarefree} fit the same expected bound.
At each of $O(\log(d+2))$ successive degrees the expected number
of attempts is bounded.

The only other quadratic dependence on $M$ is the preparation in
\eqref{eq:root}. In a proper extension, wait until the first
nonconstant $p$-th power needs a root. Then $p\Le d$. Factor
$Z^p-\xi$ by the same univariate algorithm. Its unique distinct
factor is $Z-\eta$, which supplies $\eta$ once for all layers.
Including this preparation, the expected number of univariate
calls is $O(\log(d+2))$, each of degree at most $3d$. This proves
\eqref{eq:reduction}.

For the converse, fill the bivariate table of a univariate input
with zeros in all positions involving $Y$. Degrees in $Y$ add,
so all factors are univariate. Reading the answers fits the same
table bound since the factor degrees sum to at most $d$.
\end{proof}

For comparison, use the same multiplicity and descent steps and
apply \citet[Proposition~8]{Lecerf} on each squarefree layer.
The regular line construction in Section~\ref{sec:small} makes
the polynomial monic and separable in $Y$. Handle a univariate
layer directly. For positive partial degrees at most $h$, the
reduction over $L$ uses $\widetilde O([L:\mathbb F_p]h^3)$ prime
field operations per trial and one univariate factorization of
degree at most $h$. Sample from all of $L$, rejecting collisions within each required
subset. There are $O(h^2)$ sampled elements. The size of $L$ bounds
both the expected number of draws per element and the expected
number of trials by constants. Including sampling,
\eqref{eq:univariate} and the cost of roots gives an expected bit
bound of $\widetilde O(d^3M+dM^2)$. In this comparison the bivariate
term drops from $d^3M$ to $d^2M$, while the same univariate
subroutine suffices.

For $K=\mathbb F_{p^k}$ substitute \eqref{eq:univariate} into
\eqref{eq:reduction}. Since $d^{1/2+o(1)}=O(d)$, the resulting
bound is
\begin{equation*}
  \widetilde O\bigl(dM(d+k^{o(1)}+\log p)\bigr).
\end{equation*}
In fixed characteristic, if $k\Le(d+2)^c$ for a fixed $c$, the
term $k^{o(1)}$ is $O(d)$. The bound thus matches the dense table
up to logarithmic factors. For example, $k=d^2$ gives
$\widetilde O(d^4)$ bit operations on a table of $\Theta(d^4)$ bits.
For arbitrary $k$ in fixed characteristic the bound is
$(d^2M)^{1+o(1)}$. The general lower bound of
Proposition~\ref{prop:reading} remains $\Omega(d^2M)$.

%% file: Paper/algorithms/factor.tex
\begin{algorithm}[!htbp]
\caption{Factorization over the given field}\label{alg:factor}
\Fn{\FFactor{$F$}}{
  $c\gets\operatorname{lc}(F)$, \quad $d\gets\deg F$\;
  \lIf{$d=0$}{\KwRet $c$ and an empty list}
  Choose $L$ by Lemma~\ref{lem:field} with $h=d$\;
  $H\gets F/c$ over $L$, \quad $v\gets1$\;
  Start with an empty list of factors and multiplicities\;
  \While{$H\ne1$}{
    Compute $B,R$ by \eqref{eq:digits}\;
    \If{$R\ne1$}{
      Factor $R$ by \FSquarefree and read each digit $j_g$ from \eqref{eq:line}\;
      Add $v j_g$ to the multiplicity of each $g\mid R$, starting at zero\;
      $H\gets H/\prod_{g\mid R}g^{j_g}$\;
    }
    \lIf{$H\ne1$}{$H\gets H^{1/p}$ by \eqref{eq:root}, \quad $v\gets pv$}
  }
  Form the orbit products under coefficient $|K|$-th powers if $L\ne K$\;
  \KwRet $c$ and the normalized factors over $K$ with their multiplicities\;
}
\end{algorithm}

%% file: Paper/sections/ai-use.tex
\subsection*{Declaration of AI use}
\addcontentsline{toc}{subsection}{Declaration of AI use}
We used GPT 6.3 Astra to help develop the algorithms, compare earlier
complexity bounds, draft and review the proofs, and implement and check
the numerical experiments. We take full responsibility for the paper.

%% file: Paper/appendices/a-planes.tex
\section{Plane sections in more variables}\label{sec:planes}
Let $F\in K[X_1,\ldots,X_\ell]$ have total degree $d\Ge1$
($\ell\Ge3$). For a total degree bound $h$ in $s$ variables set
\begin{equation*}
  B_s(h)=\binom{h+s}{s}.
\end{equation*}
The input lists the $B_\ell(d)$ coefficients, with the field
representation and normalization of Section~\ref{sec:introduction}.
Throughout the appendices $\widetilde O$ allows fixed powers of
$\log(B_\ell(d)+M+2)$, also when processing smaller factors.

The reduction by a common line and a plane is classical. See
\citet[Algorithm~2 and Proposition~5]{LecerfMulti} and
\citet[Corollary~11.5.36 and Remark~11.5.37]{KL}.
Already $d^3\Le6B_\ell(d)$, so a cubic bivariate cost over a fixed
field fits the size of this table. We give the bit count with
variable $\ell$ and $M$, including the steps for multiplicities.

\subsection{Operations on total degree tables}
For $h,s\Ge1$ the table contains the zero-one vectors on
$\min(s,h)$ coordinates. Hence
\begin{equation}\label{eq:tables}
  \min(s,h)\Le\log B_s(h),\qquad
  hB_{s-1}(h)=\frac{hs}{h+s}B_s(h)\Le B_s(h)\log B_s(h).
\end{equation}
For $1\Le a\Le h$ we have
\begin{equation}\label{eq:ratio}
  \frac{B_s(a)}{B_s(h)}
     =\prod_{j=1}^s\frac{a+j}{h+j}
     \Le\frac{a+1}{h+1}.
\end{equation}
Thus positive degrees summing to at most $h$ give tables of
combined length at most $2B_s(h)$. Keeping the first two factors
in \eqref{eq:ratio} gives the bound $6(a/h)^2$ for $s\Ge2$.

\begin{lemma}\label{lem:tables}
Over a field with $q>d$ elements, products of total degree tables
in $s\Le\ell$ variables whose degree bounds sum to at most $h\Le d$
cost $\widetilde O(B_s(h)\log q)$ bits. The same bound holds for
evaluation and interpolation on the grid
\begin{equation}\label{eq:grid}
  \bigl\{(x_{\alpha_1},\ldots,x_{\alpha_s}):
       \alpha_i\Ge0,\ \textstyle\sum_i\alpha_i\Le h\bigr\},
\end{equation}
where $x_0,\ldots,x_h$ are distinct field elements.
\end{lemma}

\begin{proof}
We use the lower set algorithm of \citet[Theorem~7]{HS}.
An exponent vector is stored by its positive entries and their
indices. By \eqref{eq:tables} each list has polylogarithmic bit
length. Enumerate the vectors by appending a larger index and a
positive entry within the remaining degree bound, stopping at
zero remaining degree. Each partial vector is itself an output.
Sorting gives the correspondence with the prescribed table order.

For each axis, fix the exponents on the other axes to form columns.
Generate just the nontrivial columns, by sorting all positive entries
by axis and list of other exponents and inserting the zero entry once
per column. Their combined length over all axes is at most
\begin{equation*}
  2\sum_{|\alpha|\Le h}\#\{j:\alpha_j>0\}
     \Le 2B_s(h)\log B_s(h).
\end{equation*}
A grid point uses the same list with default coordinate $x_0$.

On a column of length $v$ convert to the Newton basis
$\prod_{i<j}(X-x_i)$, $0\Le j<v$. Divide by the product for the
first half of the nodes, then recurse on the remainder for the
first half and the quotient for the second. The reverse operation
multiplies the second result by that product and adds the first.
This costs $\widetilde O(v\log q)$ bits each way.
Change all axes to Newton bases first, which only decreases
exponents. Now evaluate along each axis. A value at index $i$
uses only Newton indices at most $i$, since higher basis elements
vanish there. The lower set therefore contains every needed entry.
Invert by reversing the column operations using univariate
interpolation. Pointwise multiplication between evaluation and
interpolation gives the product. The case of a single entry is
immediate.
\end{proof}

Let $T=(T_2,\ldots,T_\ell)$ and $\mathfrak m=(T_2,\ldots,T_\ell)$.
Choose an extension $L/K$ with $q=|L|>(3d+2)^{1000}$ by
Lemma~\ref{lem:field}. Consider the coordinates, line and plane
\begin{equation}\label{eq:plane}
  X_1=\nu_1+Y,\quad X_j=\nu_j+b_jY+T_j\ (2\Le j\Le\ell),
  \qquad T=0,\quad T=\eta x.
\end{equation}
Here $\eta=(\eta_2,\ldots,\eta_\ell)$, and the parameters are sampled
independently and uniformly in $L$. A subscript zero on a polynomial
denotes its restriction to $T=0$.

The coordinate change, its inverse and both restrictions cost
$\widetilde O(B_\ell(h)\log q)$ bits at degree $h\Ge1$.
Translations use the columns of Lemma~\ref{lem:tables}. For the
shear in $T_j$, fix the remaining exponents and the sum of the
$T_j,Y$ exponents. In this homogeneous column set $Y=1$, translate
by $b_j$ and homogenize again. At least half the entries of each
nontrivial column have positive $T_j$ exponent, so the same length
estimate applies. On the plane, replace $T^\alpha$ by
$\eta^\alpha x^{|\alpha|}$ using just the positive indices.

\begin{lemma}\label{lem:series}
With $Y$-degree $O(h)$, products and monic division in $Y$ modulo
$\mathfrak m^{a+1}$, $0\Le a\Le d$, have bit complexity
\begin{equation}\label{eq:series}
  \widetilde O\bigl(h B_{\ell-1}(a)\log q\bigr).
\end{equation}
At the same cost one can lift a factorization of the line
restriction of a monic polynomial of $Y$-degree $h$ into coprime
monic factors, given the polynomial at that precision. For $a=h$,
this bound is $\widetilde O(B_\ell(h)\log q)$. At total degree at
most $h$, division by a monic polynomial of full $Y$-degree is then
exact in the sense that both quotient and remainder are recovered.
\end{lemma}

\begin{proof}
Set $T_\ell=W$ and $T_j=W Z_j$ for $2\Le j<\ell$. The power of
$W$ records total transverse degree. Its coefficient at power $i$
has degree at most $i$ in the $Z_j$ and the original exponents can
be recovered uniquely. Evaluate each coefficient in $W,Y$ on
\eqref{eq:grid} of degree $a$ in $\ell-2$ variables. At each point
multiply in $W,Y$ and discard powers of $W$ above $a$.
Every retained coefficient still has $Z$-degree at most $a$, so
interpolation is exact. Lemma~\ref{lem:tables} gives cost
$\widetilde O(h(a+1)B_{\ell-2}(a)\log q)$, within \eqref{eq:series}
by \eqref{eq:tables}, also for $a=0$.

Reverse division uses only these products and additions. For lifting
apply the proof of Lemma~\ref{lem:lift} with precision
$\mathfrak m^j$ doubled to $\mathfrak m^{\min(2j,a+1)}$.
Two errors in $\mathfrak m^j$ have product zero at the new precision,
so the same correction and inverse formulas give existence and
uniqueness. The sum of the $Y$-degrees at each depth is at most $h$.
The case $a=h$ follows from \eqref{eq:tables}. For full $Y$-degree
of the divisor, long division never increases total degree, so
reduction modulo $\mathfrak m^{h+1}$ loses no term of either result.
\end{proof}

\subsection{Preserving the factors}
\begin{lemma}\label{lem:plane}
For a fixed squarefree polynomial of degree $1\Le h\Le d$ over $L$,
except with probability $O(h^4/q)$ the following hold in
\eqref{eq:plane}. Every geometric factor has full $Y$-degree and
nonzero $Y$ derivative. The line restriction is squarefree of full
degree, $\eta\ne0$, and the geometric factors restrict to distinct
absolutely irreducible factors on the plane. The irreducible factors
over $L$ then remain irreducible over $L$ on the plane.
\end{lemma}

\begin{proof}
For a geometric factor of degree $a$, the top form at $(1,b)$
is nonzero as a polynomial in $b$, by homogeneity. The derivative
in that direction is a nonzero affine expression in $b$ with
polynomial coefficients, since some partial derivative is nonzero.
The two failure probabilities sum to at most $2h/q$ over all factors.
Before translation the resultant with the $Y$ derivative of the
whole polynomial is now nonzero, of degree at most $h^2$ in $T$
by the determinant argument of Lemma~\ref{lem:resultant}.
Conditional on $\nu_1$, the transverse offsets
$\nu_j-b_j\nu_1$ are independent and uniform. This bounds the
additional line failure probability by $h^2/q$.

Apply \citet[Lemma~4 and Theorem~5]{Kaltofen} over $\overline L$
to each geometric factor of degree $a\Ge2$. The exceptional
polynomial in $\nu,b$ has degree at most $2a^2$. Outside its zero
set the exceptional polynomial in $\eta$ has degree at most
$3a^4/2$. These results use exactly the section
\eqref{eq:plane}, with the two plane variables interchanged in
name. Linear factors already keep their degree. Summing the zero
bounds and excluding $\eta=0$ gives the stated estimate.
Distinctness follows from the squarefree line. Restriction
commutes with coefficient Frobenius after monic normalization in
$Y$, so the orbit products remain the ordinary factors.
\end{proof}

Let $R$ be monic of full $Y$-degree at most $h$, with $R_0$ squarefree.
Factor $R(\eta x,Y)$ over $L$ by Theorem~\ref{thm:factor} and make
its factors $A_i$ monic in $Y$. Their restrictions $A_i(0,Y)$
are pairwise coprime and retain their respective positive degrees. Lift this list
from the line to transverse degree $h$ by Lemma~\ref{lem:series}.
For the resulting representatives $P_i$ require
\begin{equation}\label{eq:checkplane}
  \deg P_i=\deg A_i,\qquad P_i(\eta x,Y)=A_i(x,Y).
\end{equation}
The product then has degree at most $h$ and agrees with $R$ modulo
$\mathfrak m^{h+1}$, hence equals $R$. Each $P_i$ is irreducible,
since every nonconstant divisor has full $Y$-degree and stays
nonconstant on the plane. Conversely, if the factors of $R$ retain
irreducibility, uniqueness of the lift gives acceptance.
Check degrees in the lifted arrays before copying the smaller
tables. By \eqref{eq:ratio} the work outside plane factorization
costs $\widetilde O(B_\ell(h)\log q)$ bits even on rejection.

\subsection{Repeated factors}
We need only one directional derivative in the plane algorithm.
For a monic $S$ of full $Y$-degree $h$ write $A=S_Y$. Require
$A_0\ne0$ and put $D_0=\gcd(S_0,A_0)$, made monic.
If $D_0=1$, take $D=1$. Otherwise choose a uniform $\lambda\in L$
until the two line factors are coprime,
\begin{equation*}
  \gcd\bigl(D_0,(S_0+\lambda A_0)/D_0\bigr)=1.
\end{equation*}
At each root of $D_0$ at most one $\lambda$ fails,
since $S_0/D_0,A_0/D_0$ are coprime. Lift this pair for
$S+\lambda A$ by Lemma~\ref{lem:series} to transverse degree $h$.
For the first representative $D$ require $\deg D=\deg D_0$ and
check that $D$ divides both $S$ and $A$.

Every common divisor keeps its degree on the line after monic
normalization. Thus an accepted $D$ is the monic gcd. Conversely,
if the actual gcd restricts to $D_0$, it divides $S+\lambda A$
with the prescribed line factor and uniqueness gives acceptance.
The cost is $\widetilde O(B_\ell(h)\log q)$ bits in expectation,
including the choices of $\lambda$.

Put $R=S/D$. Its line restriction $S_0/\gcd(S_0,S_0')$ is
squarefree and nonconstant. Factor $R$ using \eqref{eq:checkplane}.
An irreducible factor $g$ of $S$ occurs in $R$ exactly once if
$p\nmid e_g$ and $g_Y\ne0$, and is absent otherwise. This follows
by taking orders at $g$ in $A$. Consequently for $g\mid R$ we have
\begin{equation*}
  A/D\equiv e_g R_Y\pmod g.
\end{equation*}
As in \eqref{eq:line}, recover the lowest nonzero digits $j_g$
of these multiplicities on the line. Divide $S$ by
$\prod_{g\mid R}g^{j_g}$ and require that every exponent of every
nonzero term of the quotient be divisible by $p$. Over a perfect
field this is exactly the test for a $p$-th power. It thus
detects any missing factor with $p\nmid e_g$ and $g_Y=0$.
Products and divisions fit the same table bound by
Lemmas~\ref{lem:tables} and~\ref{lem:series}.

\begin{corollary}\label{cor:ordinary}
For $\ell\Ge3$ the complete factorization of $F$ over $K$ can
be computed in Las Vegas expected bit time
\begin{equation}\label{eq:many}
   \widetilde O\bigl(M B_\ell(d)+dM^2\bigr).
\end{equation}
This is optimal up to logarithmic factors when $dM\Le B_\ell(d)$.
With the subroutine in Corollary~\ref{cor:univariate} an alternative
upper bound is $\widetilde O(M B_\ell(d)+U_K(3d))$.
\end{corollary}

\begin{proof}
Store the leading coefficient and normalize the input. Work over
the field $L$ chosen for \eqref{eq:plane}. At degree $h$ first check
for a $p$-th power by the exponent test. If so, take its root and
recurse directly. Otherwise draw a new section, require $\eta\ne0$
and full $Y$-degree, and scale to a monic $S$. Run the derivative
and plane tests above, repeating with fresh parameters on any
failure. Extract the root of the remaining power if nonconstant.
Undo the coordinate change on the root and the extracted factors,
normalizing each in the original coordinates. This fixes the
scalar uniquely, since leading coefficients multiply.
Recurse on the root and combine the digits as in
Proposition~\ref{prop:digits}.

For success probability, apply Lemma~\ref{lem:plane} to the fixed
product of the distinct irreducible factors before making the random
choice. On the stated event all these factors have nonzero $Y$
derivative and restrict on the line to pairwise coprime squarefree
polynomials of full degree. At least one multiplicity is prime to
$p$. Hence $A_0\ne0$ and orders at the roots show that the gcd
restricts to $D_0$. The factors of $R$ stay irreducible on the
plane, and the quotient passes the power test. The explicit zero
bounds in Lemma~\ref{lem:plane} and $q>(3d+2)^{1000}$ give a
positive uniform success probability.

For nonconstant powers, \eqref{eq:root} costs
$\widetilde O(B_\ell(h)\log q)$ bits after the single preparation,
since $p\Le h$ and \eqref{eq:ratio} gives
$pB_\ell(\lfloor h/p\rfloor)\Le2B_\ell(h)$.
Sampling the $O(\ell)$ coordinates fits the same cost.
The plane call takes expected
$\widetilde O(h^2\log q+h(\log q)^2)$ bits. The remaining work
fits the table bound and the degree falls by a factor of at least
two at each recursion. Sorting and descending the resulting
factors as in Theorem~\ref{thm:factor} fit \eqref{eq:many} by
\eqref{eq:ratio}. In particular, when $L\ne K$, all coefficient
lengths for descent are polylogarithmic.

If $L=K$, use \eqref{eq:reduction} for each plane call and obtain
the single root preparation by factoring $Z^p-\xi$ only when needed.
The expected number of plane factorizations over all layers is $O(\log(d+2))$.
If $L\ne K$, \eqref{eq:many} already gives the alternative bound.
Finally, fixing the coefficient of $X_1^d$ to be one gives the
output lower bound $\Omega(MB_\ell(d))$ as in
Corollary~\ref{cor:tight}. For $d\Ge3$ the argument of
Proposition~\ref{prop:reading} also applies to every monomial
involving a variable other than $X_1$. Take that variable as $Y$
and work over the polynomial ring in all the others. The monomial
coefficient is coprime to $(X_1-1)g(X_1)$, so the same Eisenstein
test applies to all $B_\ell(d)-(d+1)$ such entries.
\end{proof}

%% file: Paper/appendices/b-absolute.tex
\section{Absolute factors from plane sections}\label{sec:absolute}
Keep $\ell\Ge3$ and suppose
\begin{equation}\label{eq:smallfield}
  M\Le\log^{O(1)}\bigl(B_\ell(d)+2\bigr).
\end{equation}
We apply Theorem~\ref{thm:factor} over an extension large enough
to split a plane section into all its absolute factors.
For an ordinary factor of degree $h$ this costs
$\widetilde O(h^3)$ bits, which fits $B_\ell(h)$.
We lift only one factor and its complement. To check the result
we need to compute a norm without writing every conjugate on a
table of degree $h$.

\subsection{A norm and its first variation}
Let $L/K$ have degree polylogarithmic in $B_\ell(d)+2$ and let
$q=|L|>(3h+2)^{1000}$ for the current degree $h\Ge1$.
In the field size and grid conditions of Appendix~\ref{sec:planes}
use $h$ in place of $d$. Logarithmic factors still refer to the
original input. For a degree $e$ extension $E/L$ in a power
basis write $\gamma$ for the $q$-power map on coefficients.
Under \eqref{eq:smallfield} a field operation or a $q$-th power in
$E$ costs $\widetilde O(e)$ bits by Section~\ref{sec:local} and
binary powering.

\begin{lemma}\label{lem:norm}
Suppose $h=ea\Le d$ with $e,a\Ge1$. For $G,V$ of total degrees at
most $a$ in $\ell$ variables over $E$, a Las Vegas algorithm computes
both coefficient tables over $L$ of the product
\begin{equation}\label{eq:norm}
  \prod_{i=0}^{e-1}\bigl(\gamma^iG+\epsilon\,\gamma^iV\bigr)
     \pmod{\epsilon^2}.
\end{equation}
Its expected bit complexity is
$\widetilde O(B_\ell(h))$.
\end{lemma}

\begin{proof}
Each output has degree at most $h$ and coefficients fixed by
$\gamma$. Keep two variables $X,Y$ free. Evaluate the other
$\ell-2$ variables on the degree $h$ grid of \eqref{eq:grid}
with nodes in $L$. Pad each of the $O(a^2)$ input coefficients
in $X,Y$ to degree $h$ in the remaining variables. Since evaluation
commutes with coefficient Frobenius, we can form the products on
the resulting bivariate slices. Interpolate the $O(h^2)$ output
coefficients over $L$. Applying \eqref{eq:tables} twice gives
the bit cost of these transformations
\begin{equation*}
  \widetilde O\bigl((ea^2+h^2)B_{\ell-2}(h)\bigr)
    \ \subseteq\ \widetilde O(B_\ell(h)).
\end{equation*}
It suffices to spend
$\widetilde O(h^2)$ bits per slice.

Write $E=L[\beta]$ with monic defining polynomial $\pi$.
Draw $a+1$ independent uniform $c_j\in L$. Set
\begin{equation*}
  \beta_j=\beta+c_j,\qquad \pi_j(X)=\pi(X-c_j).
\end{equation*}
Require the product of the $\pi_j$ to be squarefree. A collision
forces $c_j-c_k=\gamma^i\beta-\beta$ for some $0\Le i<e$.
Thus the probability of failure is at most
$\binom{a+1}{2}e/q<1/2$. Translations, a product tree and a gcd
cost $\widetilde O(e(a+1))$ bits per trial. Reuse these points on
every slice.

Generate the $e$ conjugates of the two input polynomials on a
slice by successive coefficient powers. Evaluate every coefficient
in $Y$ at the $a+1$ points in $X$, keeping each point fixed while
the coefficients run over the conjugates. Generation and evaluation
together cost $\widetilde O(e^2a^2)$ bits, since there are $O(ea)$
univariate polynomials of degree at most $a$ over $E$.
At each point multiply the $e$ polynomials in $Y$ modulo
$\epsilon^2$ by a balanced tree. Their degrees sum to at most $h$,
giving cost $\widetilde O(eh)$ bits per point. Both estimates give
$\widetilde O(h^2)$ bits for the slice.

For any output coefficient in $Y$ the unknown polynomial in $X$
belongs to $L[X]$. If its value at $\beta_j$ is $U_j(\beta)$
with $\deg U_j<e$, its residue modulo $\pi_j$ is $U_j(X-c_j)$.
The sum $e(a+1)$ of the modulus degrees exceeds $h$, so Chinese
remaindering recovers the coefficient. Translations and reconstruction
cost $\widetilde O(h)$ bits per coefficient. This proves the bound.
\end{proof}

\subsection{A field for the plane factor}
Fix a normalized irreducible factor $H$ over $K$ of degree $h$.
Choose $L$ afresh by Lemma~\ref{lem:field} for this $h$, so that
$[L:K]$ is prime to $h$. Write $\sigma$ for coefficient $|K|$-th
powers. The $\sigma$-orbit length of any absolute factor of $H$
divides $h$. Thus $\gamma=\sigma^{[L:K]}$ is transitive on the same
orbit and $H$ remains irreducible over $L$.

\begin{lemma}\label{lem:planefield}
Let $f\in L[x,Y]$ be monic of full $Y$-degree $h$. In expected
$\widetilde O(h^3)$ bits we can test irreducibility over $L$ and,
if irreducible, find its number $e$ of absolute factors and one
monic absolute factor $A$ of degree $a=h/e$. We can give the
coefficients of $A$ in $E=L[\theta]$ and a polynomial of degree
$e$ over $K$ defining both $K_e=K[\theta]$ over $K$ and $E$ over $L$.
\end{lemma}

\begin{proof}
Test by Theorem~\ref{thm:factor}. In the irreducible case the
absolute factors form one orbit of equal degrees. They are all
defined over the degree $h$ extension $L_h/L$. Construct $L_h$
by testing uniform monic polynomials. The test of
Section~\ref{sec:local} needs at most $h$ successive $q$-th powers
and $O(h)$ gcds at length $h$ per candidate. The expected number
of candidates is at most $2h$, giving $\widetilde O(h^3)$ bits.

Put $w=[L:\mathbb F_p]$. As in Lemma~\ref{lem:field}, use powers
of a random element to pass to a single prime field basis of
dimension $hw$. Ordinary elimination costs $\widetilde O(h^3)$
bits, since $w$ is polylogarithmic in the original table length.
Store the images of the $w$ basis elements of $L$, so that each
coefficient of $f$ enters the new basis in $\widetilde O(h)$ bits.
Now apply Theorem~\ref{thm:factor} over $L_h$. Its element length
is $\widetilde O(h)$, so this costs $\widetilde O(h^3)$ expected
bits and supplies the full absolute factorization. If $e=1$, take
$A=f$, $\theta=0$ and defining polynomial $Z$.

Otherwise the fixed space of $\sigma^e$ in $L_h$ is $K_e$.
Construct the matrix by $e$ successive applications of $\sigma$
to each basis element and take the kernel after subtracting the
identity. This costs $\widetilde O(eh^2+h^3)$ bits. For a uniform
$\theta$ in the fixed space, require the columns
\begin{equation*}
  b_j\theta^i,\qquad 0\Le i<e,\quad 1\Le j\Le w,
\end{equation*}
to have rank $ew$ over $\mathbb F_p$, where the $b_j$ form the
basis of $L$. Because $[L:K]$ is prime to $e$, the two powers
$\sigma,\gamma$ generate the same group on $K_e$. Thus the degree
of $\theta$ over $L$ equals its degree over $K$, and the full
degree test succeeds with probability at least one half.

Apply a left inverse of this column matrix to $\theta^e$ to read
the common defining polynomial, using the inverse inclusion into
$K$ on its coefficients. Choose a factor and make it monic in $Y$.
Its coefficients belong to the unique degree $e$ extension of $L$
in $L_h$. The same left inverse gives their coordinates in $E$.
The cost is $\widetilde O(he)$ bits per coefficient and
$\widetilde O(he a^2)$ in total, within the claimed bound.
\end{proof}

\subsection{Lifting one representative}
\begin{lemma}\label{lem:representative}
For $H$ as above one can find a normalized absolute factor $G$
and its smallest coefficient field $K_e$ in a power basis over $K$
in expected bit time $\widetilde O(B_\ell(h))$.
\end{lemma}

\begin{proof}
Draw the coordinates in \eqref{eq:plane}, require $\eta\ne0$ and
full $Y$-degree, and make the transform $S$ of $H$ monic in $Y$.
Require $S_0$ squarefree. For $f=S(\eta x,Y)$ apply
Lemma~\ref{lem:planefield}, requiring irreducibility over $L$.
On failure redraw the coordinates. When $e=1$ the
plane section is absolutely irreducible, so $H$ is too, since
restriction preserves the degree of every factor. Return $H$ over
$K$ in this case.

For $e>1$ lift the coprime monic pair
$A(0,Y),S_0/A(0,Y)$ over $E$ for $S$ modulo $\mathfrak m^{a+1}$.
Let $J$ be the first representative of transverse degree at most $a$.
Require
\begin{equation*}
  \deg J=a,\qquad J(\eta x,Y)=A(x,Y),\qquad
  \prod_{i=0}^{e-1}\gamma^iJ=S.
\end{equation*}
Check the product by Lemma~\ref{lem:norm} with zero variation.
The restriction proves that $J$ is absolutely irreducible, since
all its factors have full $Y$-degree. Its conjugates are distinct
by their restrictions. Hence $e$ is the number of absolute factors
of $H$.

Undo the affine change on $J$ over $E$ and normalize in the original
coordinates to get $G$. Its $\sigma$-orbit now has length $e$.
Its coefficients therefore generate $K_e$ over $K$. Their coordinates
in powers of $\theta$ over $L$ belong to $K$, since the same powers
give a basis of $K_e$ over $K$. Read them through the inverse inclusion.
The order of these steps matters because the affine parameters can
lie outside $K$.

On the event of Lemma~\ref{lem:plane} the geometric factors restrict
bijectively and equivariantly to those of $f$. In particular $f$ is
irreducible over $L$. The component corresponding to $A$ has degree
$a$ and is defined over $E$ in the new coordinates. Its monic form
and its complement solve the prescribed lifting problem, so all
checks succeed by uniqueness. The expected trial count is bounded.

The plane cost fits since $h^3\Le6B_\ell(h)$. For lifting, copy
into $E$ only the coefficients through transverse degree $a$.
By \eqref{eq:series} this conversion and the lift together cost
$\widetilde O(ehB_{\ell-1}(a))$ bits. Since
$B_{\ell-1}(a)/B_{\ell-1}(h)\Le (a+1)/(h+1)\Le2/e$, the cost fits
by \eqref{eq:tables}. Likewise $eB_\ell(a)\Le2B_\ell(h)$ covers
the inverse coordinate change and descent.
\end{proof}

\subsection{The constant field}
\begin{corollary}\label{cor:absolute}
For $\ell\Ge3$ under \eqref{eq:smallfield}, a Las Vegas algorithm
computes the ordinary factorization with multiplicities and, for
each normalized
ordinary factor $H$, a normalized absolute factor $G$, its smallest
coefficient field $K_e$ and an embedding of $K_e$ as the full
constant field of
\begin{equation*}
  \operatorname{Frac}\bigl(K[X_1,\ldots,X_\ell]/(H)\bigr).
\end{equation*}
The expected bit complexity is $\widetilde O(B_\ell(d))$.
The image of the generator is a quotient of polynomials over $K$
of degrees below $\deg H$. The other absolute factors are specified
by coefficient Frobenius.
\end{corollary}

\begin{proof}
Use Corollary~\ref{cor:ordinary} and Lemma~\ref{lem:representative}.
Fix $H$ of degree $h$. Reduction modulo $G$ embeds its function field
in the function field of $G$ over $\overline K$. Indeed a polynomial
over $K$ divisible by $G$ is divisible by its full conjugate product
$H$, with quotient over $K$ by Frobenius invariance.
Every element algebraic over $K$ in the larger field is a scalar,
since its polynomial splits over $\overline K$. The map $\sigma^e$
fixes $G$ and acts trivially on $K$ and the variables. Hence it fixes
the embedded field pointwise, so such a scalar lies in $K_e$.
For $e=1$ the generator zero is represented by $0/1$.

For $e>1$ choose a coordinate derivative $\partial$ with $\partial H\ne0$.
It exists by perfection and irreducibility. The degree bound
$\deg\partial H<h$ implies that it is nonzero modulo $G$.
In the original coordinates take $V=\theta\,\partial G$
in \eqref{eq:norm}, and write $G_i=\gamma^iG$. The two outputs are
\begin{equation*}
  H=\prod_{i=0}^{e-1}G_i,\qquad
  P=\sum_{i=0}^{e-1}(\gamma^i\theta)(\partial G_i)
                 \prod_{j\ne i}G_j.
\end{equation*}
Both are defined over $K$, since the pairs
$(G_i,\gamma^i\theta)$ form a complete $\sigma$-orbit by coprimality
of $[L:K]$ and $e$. Also $\deg P<h$.
Modulo $G$ only the term with $i=0$ remains, giving
$P\equiv\theta\,\partial H\pmod G$. Hence $P/\partial H$ maps to
$\theta$. This identifies the full constant field.

Scan the nonzero terms of $H$ for a positive exponent prime to $p$.
This search, the two differentiations and the field conversions cost $\widetilde O(B_\ell(h)+eB_\ell(h/e))$
bits. Apply Lemma~\ref{lem:norm} for the same table bound.
The degrees of the distinct $H$ sum to at most $d$, so
\eqref{eq:ratio} bounds the total cost and output length. Every
absolute factor has the multiplicity of its ordinary factor.
\end{proof}

%% file: Paper/appendices/c-precision.tex
\section{Low-precision recombination}\label{sec:early}
Consider the regular line $T=0$ over $L=\mathbb F_q$ of characteristic
$p$. Fix monic polynomials $g_1,\ldots,g_s$ of positive degrees
$h_1,\ldots,h_s$ whose product is squarefree. Its $r$ monic
irreducible factors form $s$ prescribed blocks, one for each $g_b$.
Write
\begin{equation*}
 f=\prod_{b=1}^s f_b,\qquad f_b(0,Y)=g_b(Y),\qquad
 \deg f_b=h_b,\qquad d=\sum_{b=1}^s h_b.
\end{equation*}
We ask when the lifts modulo $T^m$ identify the prescribed blocks.
An $f_b$ may itself be reducible. The algorithm sees the product and
the factored fiber, and the partition is used to measure recovery.

\subsection{Two tests on the same lifts}
Take $m\Ge2$. For the lift $F_i=F_i(T^m)$ of Section~\ref{sec:local}
put $B_i=Z^{\deg_Y F_i}F_i(T,1/Z)$. It has constant term one in $Z$.
For $1\Le k<t<m$ the entry of column $i$ is
\begin{equation}\label{eq:earlyrows}
 [T^t Z^k]\,
 \begin{cases}
   -Z(B_i)_Z/B_i & p\nmid k,\\
   -T(B_i)_T/B_i & p\mid k,\ p\nmid t.
 \end{cases}
\end{equation}
The power sum test takes just the first case. The second test takes
both cases. Both omit pairs with $p\mid k$ and $p\mid t$.
Multiplication by $T$ after differentiation makes $T\partial_T$
well defined modulo $T^m$.

Write $A$ for either matrix, $N$ for its number of rows and $H=m-2$.
Counting by $t$ in the first case and deleting the pairs of multiples
of $p$ from the full triangle in the second gives, respectively,
\begin{equation}\label{eq:earlycounts}
 N=\sum_{\ell=1}^H\bigl(\ell-\lfloor\ell/p\rfloor\bigr),
 \qquad
 N=\binom{H+1}{2}-\binom{\lfloor(H+1)/p\rfloor}{2}.
\end{equation}
In this appendix $W\subset L^r$ denotes the labels constant on the
prescribed blocks. Within block $b$ the product of the $B_i$ is
$Z^{h_b}f_b(T,1/Z)$ modulo $T^m$ by Lemma~\ref{lem:lift}. Its terms
satisfy $t\Le k$. This condition is preserved by products, inversion
of a series with constant term one and both Euler derivatives.
Logarithmic derivatives add under multiplication. Hence $W\subseteq
\ker A$, and the same argument keeps every actual factor indicator.
Grouping equal columns of a kernel basis written in rows recovers
the prescribed blocks precisely when
\begin{equation}\label{eq:earlyrecovery}
             \ker A=W,\qquad\text{equivalently}\qquad
             \operatorname{rank}_L A=r-s.
\end{equation}
The certification at the end of Section~\ref{sec:local} applies
even if recovery fails.

For each geometric root $\alpha$ of the fiber let $x_\alpha(T)$ be
its lift. Expanding the logarithmic derivatives of $1-x_\alpha Z$
gives the contributions $x_\alpha^k$ and
$T x'_\alpha x_\alpha^{k-1}$ to the two coefficients of $Z^k$.
For a first variation $\delta x_\alpha$ the change in
\eqref{eq:earlyrows} from this root is
\begin{equation}\label{eq:earlyvariation}
 \gamma[T^t]\,x_\alpha^{k-1}\delta x_\alpha,\qquad
 \gamma=\begin{cases}
 k & p\nmid k,\\
 t & p\mid k,\ p\nmid t.
 \end{cases}
\end{equation}
Indeed in the second case we apply $T\partial_T$
to $x_\alpha^{k-1}\delta x_\alpha$.

\begin{proposition}\label{prop:earlygeneric}
For every prescribed fiber and partition, the generic rank of $A$
is $\min(N,r-s)$. Here we vary the remaining coefficients of the $f_b$
over $\overline L$ and compute rank over $\overline L$, keeping one
column per original local irreducible over $L$.
\end{proposition}

\begin{proof}
The upper bound follows from the indicators. Each root coefficient
is polynomial in the parameters, since successive solution divides
only by $g_b'(\alpha)\ne0$. It suffices to exhibit a nonzero minor
of size $u=\min(N,r-s)$. Assume $u>0$.

Choose one root per local irreducible. In each block reserve some
of these roots as parents and one further root as a terminal vertex,
with $u$ parents in all. Form one directed path per block, ordering
the parents as specified below. Give every geometric root an
independent slope $b_\alpha$, write $L_\alpha=\alpha+b_\alpha T$
and specialize
\begin{equation*}
 f_b=\prod_\alpha(Y-L_\alpha)
    +\epsilon T^2\sum_{(\alpha,\beta)}
                 \prod_{\eta\ne\alpha,\beta}(Y-L_\eta).
\end{equation*}
The products range over roots of $g_b$ and the sum over edges of
its path. This preserves the degree and the fiber.
At $\epsilon=0$ all rows vanish. One edge contributes the variation
$-T^2/(L_\alpha-L_\beta)$ at $\alpha$ and its negative at $\beta$.
Putting
\begin{equation*}
 x=\frac{b_\beta-b_\alpha}{\alpha-\beta},\qquad
 y=\alpha x+b_\alpha=\beta x+b_\beta,
\end{equation*}
we obtain from \eqref{eq:earlyvariation} the contribution on labels $z$
\begin{equation*}
 -\frac{\gamma}{\alpha-\beta}x^{t-k-1}y^{k-1}(z_\alpha-z_\beta).
\end{equation*}
Indeed $[T^{t-2}]\,L_\alpha^{k-1}/(1-xT)=x^{t-k-1}y^{k-1}$.
Here $z_\alpha$ is the label of the local factor containing $\alpha$.
The edge differences are independent since the paths form a forest.

It remains to select $u$ monomials $x^{e-a}y^a$, with $e=t-2$
and $a=k-1$, whose evaluations on the edges are independent.
Take the lowest $u$ row degrees, allowing a partial last degree.
Assign parents in decreasing order of degree. At degree $e$ at
least $e+1$ parents remain since each smaller degree needs at least
one row. By interpolation the allowed powers $X^a$ have independent
evaluations on these distinct parents. Choose a nonsingular minor
of the required size, retaining its powers and removing its parents.

Within each block connect the parents in reverse assignment order
and finish at its terminal vertex. In assignment order the child
slope of an edge occurs in no later column. In a row of degree $e$
its coefficient at power $e$ is $\alpha^a/(\alpha-\beta)^e$,
independent of the parent slope. In the evaluation determinant
extract the assigned powers of the child slopes in order. Each
extraction forces the largest remaining degree. The resulting
coefficient is the product of the selected minors up to sign and
nonzero column factors. Thus the first variation has rank $u$,
and a minor of $A$ has nonzero coefficient of $\epsilon^u$.
\end{proof}

\subsection{Relations among labels}
Fix the $g_b$ and draw all remaining coefficients of the $f_b$
independently and uniformly in $L$, subject to the total degree
bounds. Suppose $H\Ge1$ and $h_b\Ge H$ whenever block $b$ has more
than one local factor. Singleton blocks give zero columns. We may
omit them and their labels, leaving $r-s$ unchanged. In counts we
keep $s$ as an upper bound on the number of remaining blocks.

Represent a class $v\in L^r/W$ on block $b$ by the residue $v_b$
modulo $g_b$ equal to the assigned scalar modulo each local factor.
A different representative adds a constant on each block.
A relation of height at most $a$ on $v_1,\ldots,v_j$ consists of
polynomials $P_i,C_b\in L[Y]$ of degrees at most $a$ with
\begin{equation}\label{eq:labelrelation}
 \sum_{i=1}^j P_i v_{i,b}\equiv C_b\pmod{g_b}
 \quad\text{for every }b,\qquad (P_1,\ldots,P_j)\ne0 .
\end{equation}
Existence is independent of representatives. Call a list free if
it has no relation of height below $H$. The empty list is free.
Height zero detects scalar dependence in the quotient.

\begin{lemma}\label{lem:earlyfree}
A free list of length $j$ lies in $\ker A/W$ with probability
$q^{-jN}$.
\end{lemma}

\begin{proof}
At order $t=\ell+1$ with $1\Le\ell\Le H$, condition on all lower
orders of the blocks. The new coefficient in block $b$ is a uniform
polynomial of degree at most $h_b-t$, with only zero allowed for a
negative bound. Changing it by $D_b$ changes $[T^t]x_\alpha$ by
$-D_b(\alpha)/g_b'(\alpha)$ at a root of $g_b$, by substitution
modulo $T^{t+1}$. Thus the outputs at this order are affine in the
new coefficients. By \eqref{eq:earlyvariation} the change for $v_i$
in row $(k,t)$ is
\begin{equation*}
 -\gamma\sum_b\sum_{g_b(\alpha)=0}
       \frac{\alpha^{k-1}v_{i,b}(\alpha)D_b(\alpha)}{g_b'(\alpha)} .
\end{equation*}

By interpolation, summing $U(\alpha)/g_b'(\alpha)$ over the roots
extracts $[Y^{h_b-1}]\,(U\bmod g_b)$. The resulting multiplication
pairing is nondegenerate. Pair a nonzero remainder of degree $u$
with $Y^{h_b-1-u}$. The annihilator of the possible $D_b$ contains
the remainders of degree at most $\ell-1$ by degree, and has
dimension $h_b-(h_b-\ell)=\ell$, so these exhaust it.

Absorb the nonzero $\gamma$ into the row weights. A nonzero
dependence among the linear parts is therefore exactly a relation
\eqref{eq:labelrelation} of height at most $\ell-1$ with $P_i$
supported on the powers $Y^{k-1}$ tested on $v_i$ at this order.
For a free list the affine map is surjective. Its output is uniform
for every history. Multiply the probabilities of zero over the orders.
\end{proof}

\begin{lemma}\label{lem:earlyextension}
Fix a free list of length $j$. At most $q^{(j+1+s)(a+1)}$ vectors
extend it to a list with a relation of height at most $a<H$.
If the enlarged list is independent and its least relation height
is $\lambda<H$, the probability that it lies in $\ker A/W$ is at most
\begin{equation*}
                         q^{-jN-\lambda H/16}.
\end{equation*}
\end{lemma}

\begin{proof}
Choose the $j+1$ coefficients on the labels in \eqref{eq:labelrelation}.
The coefficient $P$ of the extra vector $v$ is nonzero by freedom.
On block $b$ put $e=\deg\gcd(P,g_b)$. Compatibility fixes $C_b$
modulo this gcd, leaving at most $q^{a+1-e}$ choices. Each gives
at most $q^e$ possibilities for $v_b$, since the kernel of
multiplication by $P$ consists of multiples of $g_b/\gcd(P,g_b)$.
Restricting to local labels and taking classes gives the count.

For the probability bound keep the full chosen test on the free
list and only the power sums on $v$. Write
$b(\ell)=\ell-\lfloor\ell/p\rfloor$ for $\ell>0$, and zero otherwise.
The old rows retain their full conditional rank. For $\ell\Le\lambda$
all $b(\ell)$ new rows also increase the rank, by the dependence
criterion in the proof of Lemma~\ref{lem:earlyfree}. If
$\lambda\Ge H/4$ their total contribution is at least
$\lambda^2/4\Ge\lambda H/16$.

Suppose $1\Le\lambda<H/4$. Fix a shortest relation. For any
dependence at $\ell\Le H-\lambda$, eliminate the coefficient of $v$
between the two relations by cross multiplication. The resulting
coefficients on the free list vanish since their degrees are at most
$\ell-1+\lambda<H$. The resulting remainders also vanish as
polynomials since their degrees are below $h_b$. Hence the two
tuples, including their remainders, are proportional over $L(Y)$.

Choose a degree $\lambda$ component of the shortest tuple. Divide
the corresponding component of the other tuple by it and subtract
the quotient times the shortest tuple. The difference still satisfies
the congruences and lies on the same line. If nonzero, its selected
component has degree below $\lambda$, hence so do all components.
Its coefficient on $v$ would be nonzero, contradicting minimality.
Thus each dependence is a polynomial multiple of the shortest tuple.

For $\lambda<\ell\Le H-\lambda$ the multiplier has degree at
most $\ell-1-\lambda$.
Projection to the coefficient of $v$ is injective by freedom.
The leading degrees in its image lie in an interval of length
$\ell-\lambda$ and avoid $-1$ modulo $p$, since only power sums
are used on $v$. An echelon basis has distinct leading degrees.
The dependence space thus has dimension at most $b(\ell-\lambda)$.
The additional rank through layer $H-\lambda$ is at least
\begin{equation*}
 \sum_{\ell=1}^{H-\lambda}\bigl(b(\ell)-b(\ell-\lambda)\bigr)
 =\sum_{\ell=H-2\lambda+1}^{H-\lambda} b(\ell)
 \Ge \lambda(H-2\lambda)/2\Ge\lambda H/4.
\end{equation*}
An affine test of rank $u$ vanishes with conditional probability at
most $q^{-u}$, including the inconsistent case. Multiplication gives
the claim, since independence excludes $\lambda=0$.
\end{proof}

\subsection{The critical probability}
Fix $q,s$ and let $H=m-2$ tend to infinity under the preceding
coefficient model and degree conditions. The row surplus is
$\Delta=N-(r-s)$. By \eqref{eq:earlyrecovery} recovery is
impossible for $\Delta<0$.

\begin{theorem}\label{thm:critical}
For either test with $\Delta\Ge0$, uniformly in the prescribed fiber
and partition,
\begin{equation}\label{eq:uniformrank}
 \biggl|\Pr(\ker A=W)-\prod_{i=\Delta+1}^{N}(1-q^{-i})\biggr|
 \Le q^{-\Omega(H)}.
\end{equation}
For fixed $\Delta\Ge0$ the recovery probability therefore tends
to $\prod_{i>\Delta}(1-q^{-i})$.
\end{theorem}

\begin{proof}
Compare $D=\dim(\ker A/W)$ with the nullity of a uniform matrix
with $N$ rows and $r-s$ columns. The number of ordered independent
$k$-tuples in dimension $u$ is
\begin{equation*}
                       I_k(u)=\prod_{i=0}^{k-1}(q^u-q^i).
\end{equation*}
The uniform matrix kills each independent tuple with probability
$q^{-kN}$. For free tuples this agrees with Lemma~\ref{lem:earlyfree}.
In any other independent tuple mark a maximal free sublist of length
$j<k$. Each remaining vector has a least relation height with this
sublist. Let $\lambda$ be the largest such height.
There are at most $2^k$ ways to mark the positions
and at most $q^{j(r-s)}$ ways to fill them. Count the other vectors
by Lemma~\ref{lem:earlyextension} and apply its probability bound
to one attaining $\lambda$. This bound also dominates $q^{-kN}$
since $N\Ge H^2/4$ by \eqref{eq:earlycounts}. We obtain
\begin{equation*}
 \bigl|\mathbb E I_k(D)-I_k(r-s)q^{-kN}\bigr|
 \Le 2^k\sum_{j=0}^{k-1}\sum_{\lambda=1}^{H-1}
 q^{-j\Delta+(k-j)(j+1+s)(\lambda+1)-\lambda H/16}.
\end{equation*}
For $k\Le a=\lfloor\sqrt H/16\rfloor$ and all large $H$ the
positive term in the exponent is at most
$2k(k+s)\lambda\Le\lambda H/32$. The error in these expected
counts is thus $q^{-\Omega(H)}$ uniformly through $k=a$.

To recover the probability of nullity zero, let
$G(u,k)=I_k(u)/I_k(k)$ count the $k$-dimensional subspaces, and
set $G(u,-1)=0$. With $u>0$, fix a line. Subspaces containing it
give $(k-1)$-spaces in the quotient. Each $k$-space in the quotient
has $q^k$ lifts disjoint from the line, by taking graphs. Thus
$G(u,k)=q^kG(u-1,k)+G(u-1,k-1)$. Substituting cancels adjacent
terms and gives
\begin{equation*}
 \sum_{k=0}^b(-1)^kq^{k(k-1)/2}G(u,k)
 =\begin{cases}
     1 & u=0,\\
     (-1)^b q^{b(b+1)/2}G(u-1,b) & u>0 .
   \end{cases}
\end{equation*}
Even truncations bound the indicator of $u=0$ from above and odd
ones from below. The absolute coefficients of $I_k(u)$ are
\begin{equation*}
 \frac{q^{k(k-1)/2}}{I_k(k)}
 =\frac{q^{-k(k+1)/2}}{\prod_{i=1}^k(1-q^{-i})}.
\end{equation*}
These are summable since the denominator on the right tends to a
positive limit. For $b=a,a-1$ the expected bounds for the two
nullities thus differ by at most $q^{-\Omega(H)}$. For the uniform
matrix the gap between its two bounds is $O(q^{-a(a+1)/2})$
since $I_a(r-s)q^{-aN}\Le1$. This proves the comparison, as the
gap too is $q^{-\Omega(H)}$. Exposing the uniform columns in order
gives the product in \eqref{eq:uniformrank}, including the empty
product when $r=s$.
\end{proof}

\begin{corollary}\label{cor:earlyorder}
Fix $q$ and $s$. Take the first precision with at least $r-1$ rows
and add one order. This choice does not require $s$. For power sums
and both derivatives, respectively, it gives
\begin{equation*}
 m=\sqrt{\frac{2r}{1-1/p}}+O(1),\qquad
 m=\sqrt{\frac{2r}{1-1/p^2}}+O(1).
\end{equation*}
As $r\to\infty$, if the degree conditions hold at this precision,
the probability of failing to recover the specified blocks is at
most $q^{-\Omega(\sqrt r)}$. Given $f\bmod T^m$ and the factored
fiber, forming the groups takes $\widetilde O(d\sqrt r+r^\omega)$
bit operations.
\end{corollary}

\begin{proof}
By \eqref{eq:earlycounts} the quadratic terms of $N$ are
$(1-1/p)H^2/2$ and $(1-1/p^2)H^2/2$ with errors $O(H)$.
The last order adds at least $H/2$ rows. Apply
Theorem~\ref{thm:critical} and use
$\sum_{i>\Delta}q^{-i}=q^{-\Delta}/(q-1)$.

Lemma~\ref{lem:lift} gives the lifts in $\widetilde O(dm)$ bits.
For each column a rectangle of lengths $m,m$ suffices for the
two divisions, costing $\widetilde O(m^2)$ bits. There are $O(r)$
rows. Over fixed $L$, expansion in a prime field basis changes
both dimensions by a constant factor. A prime field basis of the
solution space suffices to test equality of coordinates. Apply
Lemma~\ref{lem:kernel} and sort the columns.
\end{proof}

This cost concerns grouping alone. For a fixed input the required
precision can be much higher. For example, let $Q>1$ be a power of
$q$. The polynomial $Y^Q-Y-T$ is irreducible since it is linear
in $T$ with unit leading coefficient. Its fiber at zero is squarefree
with at least $q$ local factors. Each branch equals $\alpha-T$
modulo $T^Q$, so every row of either test vanishes for $m\Le Q$.

%% file: Paper/appendices/c-experiments.tex
\subsection{Numerical verification}\label{sec:earlydata}
\input{appendices/c-data}
We sampled $114{,}432$ inputs over prime fields. We assigned the first
$r$ monic irreducibles cyclically to $s$ blocks, ordering by degree
and then by the integer with their coefficients as base $p$ digits,
constant term first. We drew the remaining coefficients by rejection
sampling with fixed seeds of MT19937-64. Both tests used prefixes
of the same lifts of the product.
We checked every row on the block indicators, compared partitions at
rank $r-s$ and verified all node products on the first draw per seed.
The accompanying files give the code, seeds, ranks and timings.

For each test let $m_*$ be the first precision with $N\Ge r-s$.
Figure~\ref{fig:early} uses one block and $256$ draws at each of
the $63$ sizes $8\Le r\Le256$ with $r\equiv0,1\pmod8$.
Two orders past $m_*$ for power sums, at most three draws per size
and test remained unresolved. Both middle order statistics were known.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.35pt,y=4.65pt,every node/.style={font=\small}]
  \foreach \v in {8,16,24,32}{
    \draw[Rule!70,thin] (0,\v)--(256,\v);
    \node[anchor=east] at (0,\v) {\v};
  }
  \draw[Ink,thin] (0,35)--(0,4)--(256,4);
  \foreach \v in {8,32,64,96,128,160,192,224,256}{
    \draw[Ink,thin] (\v,4)--(\v,3.35);
    \node[anchor=north] at (\v,3.3) {\v};
  }
  \node[anchor=south] at (0,35) {$m$};
  \node[anchor=west] at (261,4) {$r$};
  \EarlyPowersCurve
  \EarlyBothCurve
  \foreach \u/\v/\w in \EarlyPowersPoints {
    \ifdim\v pt>\w pt
      \fill[Ink] (\u,\v) circle[radius=1.5pt];
    \else
      \fill[Ink] (\u,\v) circle[radius=.57pt];
    \fi
  }
  \foreach \u/\v/\w in \EarlyBothPoints {
    \ifdim\v pt>\w pt
      \fill[Copper] (\u-1,\v-.29) rectangle (\u+1,\v+.29);
    \else
      \fill[Copper] (\u-.40,\v-.116) rectangle (\u+.40,\v+.116);
    \fi
  }
  \node[anchor=west,text=Ink] at (259,33) {Power sums};
  \node[anchor=west,text=Copper] at (259,28) {Both derivatives};
\end{tikzpicture}
\caption{Precision over $\mathbb F_2$ for one block. Steps give $m_*$
from \eqref{eq:earlycounts}. Circles and squares give the median
first recovery for power sums and both derivatives, respectively.
Larger markers indicate medians above $m_*$.}
\label{fig:early}
\end{figure}

The median was $m_*$ at 57 sizes for the power sums and at 59
for both derivatives. In each remaining case it was $m_*+1$.
To observe the transition over several fields we fixed $m=12$,
$s=1$ and chose $r=N+1$ for each test. For $p=17,101$ the rows
coincide, so each draw served both tests.
Table~\ref{tab:earlyfields} gives the results.

\begin{table}[!htb]
\centering\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
&&\multicolumn{3}{c}{Power sums}&\multicolumn{3}{c}{Both derivatives}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
$p$ & Uniform & $r$ & $m=12$ & $m=13$ & $r$ & $m=12$ & $m=13$\\
\midrule
\EarlyFields
\bottomrule
\end{tabular*}
\caption{Recovery percentages for square systems on the quotient
at $m=12$ and one order later, with $8{,}192$ draws per distinct
fiber. The uniform column gives \eqref{eq:uniformrank} at $m=12$
rounded to two decimals for both tests.}
\label{tab:earlyfields}
\end{table}
\FloatBarrier
\Needspace{8\baselineskip}

To vary the row surplus, we kept the same binary fiber with $r=91$
and $d=652$ and varied the number of blocks. We made $8{,}192$
new draws for each partition through precision 22. At this sample
size the standard error of a proportion under independent sampling
is at most $0.56$ percentage points. Table~\ref{tab:earlyblocks}
orders the tests by their surplus at $m_*$. For instance, with
three surplus rows the two-block and four-block experiments give
$87.78\%$ and $87.45\%$, against the uniform value $88.01\%$.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Test & $s$ & $m_*$ & $\Delta$ & Uniform & At $m_*$ & At $m_*+1$\\
\midrule
\EarlyBlocks
\bottomrule
\end{tabular*}
\caption{Recovery percentages on one fixed fiber over $\mathbb F_2$.
The uniform column gives the product in \eqref{eq:uniformrank}
at $m_*$. The two tests use power sums alone or both derivatives.}
\label{tab:earlyblocks}
\end{table}

Corollary~\ref{cor:earlyorder} uses only $r$ and gives the same
precision for all four partitions. For power sums, $22{,}333$ of the
$32{,}768$ inputs gave recovery at $m=20$ and $32{,}755$ at the
prescribed $m=21$. For both derivatives the counts were $29{,}564$
at $m=17$ and $32{,}767$ at the prescribed $m=18$. The latter
includes all $8{,}192$ draws with $s=7$.

The one failure with both derivatives at $m=18$ had $s=1$ and
$f(T,0)\equiv T^{21}\pmod{T^{22}}$. Thus the simple fiber factor
$Y$ still lifts to $Y$ modulo $T^{21}$. Its reversal is one at
that precision, giving a zero column. At $m=22$ both matrices
have rank 90.

We timed one grouping attempt from a prepared fiber tree through
lifting, forming the rows, elimination and grouping. We retained
unsuccessful attempts and excluded sample generation, tree
preparation, retries and exact reconstruction.
The program uses ordinary polynomial products and Gaussian
elimination. We used GCC 16.2.1 with optimization level 3 and
native instructions on one core of an AMD Ryzen 9 9950X3D.
For the first 31 draws at each of the five sizes in
Table~\ref{tab:earlytime} we warmed up both tests, then timed
five pairs in alternating order. We report the median over
inputs of the five-run medians.

\begin{table}[!ht]
\centering\small
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
&&\multicolumn{2}{c}{Precision}&\multicolumn{2}{c}{Time (ms)}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$r$ & $d$ & Power sums & Both & Power sums & Both\\
\midrule
\EarlyTimes
\bottomrule
\end{tabular*}
\caption{Time for one grouping attempt over $\mathbb F_2$ at the
precisions of Corollary~\ref{cor:earlyorder}.}
\label{tab:earlytime}
\end{table}
\FloatBarrier

%% file: Paper/appendices/c-data.tex
\newcommand*{\EarlyPowersCurve}{%
\draw[Ink,line width=.5pt] (8,7) -| (11,8) -| (14,9) -| (18,10) -| (22,11) -|
(27,12) -| (32,13) -| (38,14) -| (44,15) -| (51,16) -| (58,17) -| (66,18) -|
(74,19) -| (83,20) -| (92,21) -| (102,22) -| (112,23) -| (123,24) -| (134,25) -|
(146,26) -| (158,27) -| (171,28) -| (184,29) -| (198,30) -| (212,31) -| (227,32)
-| (242,33) -| (256,33);
}
\newcommand*{\EarlyPowersPoints}{%
8/7.0/7, 9/7.0/7, 16/9.0/9, 17/10.0/9, 24/11.0/11, 25/11.0/11, 32/13.0/13,
33/13.0/13, 40/14.0/14, 41/14.0/14, 48/15.0/15, 49/15.0/15, 56/16.0/16,
57/17.0/16, 64/17.0/17, 65/18.0/17, 72/18.0/18, 73/19.0/18, 80/19.0/19,
81/19.0/19, 88/20.0/20, 89/20.0/20, 96/21.0/21, 97/21.0/21, 104/22.0/22,
105/22.0/22, 112/23.0/23, 113/23.0/23, 120/23.0/23, 121/23.0/23, 128/24.0/24,
129/24.0/24, 136/25.0/25, 137/25.0/25, 144/25.0/25, 145/26.0/25, 152/26.0/26,
153/26.0/26, 160/27.0/27, 161/27.0/27, 168/27.0/27, 169/27.0/27, 176/28.0/28,
177/28.0/28, 184/29.0/29, 185/29.0/29, 192/29.0/29, 193/29.0/29, 200/30.0/30,
201/30.0/30, 208/30.0/30, 209/30.0/30, 216/31.0/31, 217/31.0/31, 224/31.0/31,
225/31.0/31, 232/32.0/32, 233/32.0/32, 240/32.0/32, 241/33.0/32, 248/33.0/33,
249/33.0/33, 256/33.0/33
}
\newcommand*{\EarlyBothCurve}{%
\draw[Copper,line width=.5pt] (8,6) -| (11,7) -| (14,8) -| (20,9) -| (24,10) -|
(32,11) -| (37,12) -| (47,13) -| (53,14) -| (65,15) -| (72,16) -| (86,17) -|
(94,18) -| (110,19) -| (119,20) -| (137,21) -| (147,22) -| (167,23) -| (178,24)
-| (200,25) -| (212,26) -| (236,27) -| (249,28) -| (256,28);
}
\newcommand*{\EarlyBothPoints}{%
8/6.0/6, 9/6.0/6, 16/8.0/8, 17/8.0/8, 24/10.0/10, 25/10.0/10, 32/11.0/11,
33/11.0/11, 40/12.0/12, 41/12.0/12, 48/13.0/13, 49/13.0/13, 56/14.0/14,
57/14.0/14, 64/15.0/14, 65/15.0/15, 72/16.0/16, 73/16.0/16, 80/16.0/16,
81/16.0/16, 88/17.0/17, 89/17.0/17, 96/18.0/18, 97/18.0/18, 104/18.0/18,
105/18.0/18, 112/19.0/19, 113/19.0/19, 120/20.0/20, 121/20.0/20, 128/20.0/20,
129/20.0/20, 136/21.0/20, 137/21.0/21, 144/21.0/21, 145/21.0/21, 152/22.0/22,
153/22.0/22, 160/22.0/22, 161/22.0/22, 168/23.0/23, 169/23.0/23, 176/23.0/23,
177/24.0/23, 184/24.0/24, 185/24.0/24, 192/24.0/24, 193/24.0/24, 200/25.0/25,
201/25.0/25, 208/25.0/25, 209/25.0/25, 216/26.0/26, 217/26.0/26, 224/26.0/26,
225/26.0/26, 232/26.0/26, 233/26.0/26, 240/27.0/27, 241/27.0/27, 248/28.0/27,
249/28.0/28, 256/28.0/28
}
\newcommand*{\EarlyBlocks}{%
  Powers & 1 & 20 & 0 & 28.88 & 28.89 & 99.90 \\
  Both & 7 & 16 & 0 & 28.88 & 29.58 & 99.55 \\
  Powers & 2 & 20 & 1 & 57.76 & 57.64 & 99.95 \\
  Both & 1 & 17 & 2 & 77.01 & 76.70 & 99.99 \\
  Both & 2 & 17 & 3 & 88.01 & 87.78 & 100.00 \\
  Powers & 4 & 20 & 3 & 88.01 & 87.45 & 99.99 \\
  Both & 4 & 17 & 5 & 96.91 & 96.86 & 100.00 \\
  Powers & 7 & 20 & 6 & 98.45 & 98.63 & 100.00 \\
}
\newcommand*{\EarlyFields}{%
  2 & 28.88 & 31 & 28.71 & 98.34 & 46 & 28.71 & 98.16 \\
  3 & 56.01 & 41 & 56.16 & 100.00 & 53 & 55.92 & 100.00 \\
  5 & 76.03 & 49 & 76.00 & 100.00 & 55 & 76.46 & 100.00 \\
  17 & 93.77 & 56 & 93.35 & 100.00 & 56 & 93.35 & 100.00 \\
  101 & 99.00 & 56 & 98.93 & 100.00 & 56 & 98.93 & 100.00 \\
}
\newcommand*{\EarlyTimes}{%
  16 & 64 & 10 & 9 & 0.072 & 0.066 \\
  32 & 169 & 14 & 12 & 0.472 & 0.399 \\
  64 & 416 & 18 & 15 & 2.232 & 1.788 \\
  128 & 986 & 25 & 21 & 11.459 & 9.114 \\
  256 & 2296 & 34 & 29 & 63.229 & 50.829 \\
}